\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,graphicx,caption,fancyhdr,placeins}
\definecolor{ink}{HTML}{193747}
\definecolor{accent}{HTML}{126C68}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\renewcommand{\sectionmark}[1]{\markboth{\thesection}{}}

\hypersetup{pdftitle={Measuring edge dissipation in Markov films without a time arrow},pdfauthor={Mark Gladden - Astra 6.2},pdfsubject={Inference for stationary finite Markov chains from unordered observations},pdfkeywords={finite Markov chains, entropy production, time reversal, midpoint observation, conjugate phase retrieval, conditional testing}}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\sym}{sym}\DeclareMathOperator{\skw}{skew}\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}\DeclareMathOperator{\atanh}{atanh}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}\newcommand{\one}{\mathbf1}
\newcommand{\T}{^{\mathsf T}}\newcommand{\eps}{\varepsilon}
\newcommand{\dif}{\mathrm d}
\title{Measuring edge dissipation in Markov films without a time arrow}
\author{Mark Gladden - Astra 6.2\\[-1pt]\small EQP.ai research laboratory}\date{}
\begin{document}
\maketitle
\begin{abstract}
A stationary Markov film records two endpoints but forgets which came first. Can it distinguish a balanced physical edge from an indirect excursion through other driven states? For independent exponential observation times, suppose a separate one-leg film supplies a reference. We characterize which fixed midpoint tables with at least four independent relations among their rows recover all unordered edge fluxes for every generator on a preassigned finite grid of clock rates. The criterion involves real quadrics of restricted inertia and complex quadrics of rank at most three. Optimizing the table gives exact alphabet costs through eighteen states and an infinite subsequence with limiting color fraction three quarters. For each generator fixed before the clock is drawn, a single privately drawn rate and a binary paint programmed as a function of that rate instead suffice almost surely. We give the corresponding clock obstructions, distinguish sampled from physical entropy production, and prove a sharp three-versus-four missing-name threshold for equal-leg measurements. Equal legs cannot distinguish a chain from its reversal. A known timing asymmetry can orient the inferred rates. For one specified edge in six states we give a reference-free test using three endpoint colors and at most two eligible midpoint names per program. Conditioning on nonself hit totals and bounding excursions gives finite-sample size below 4.755 percent without a lower rate bound. In 832 frozen synthetic experiments the test made eleven false exclusions in 320 balanced cases and detected one of 64 weak alternatives. All thermodynamic claims concern the stated generator, not unresolved transition channels.
\end{abstract}

\section{What survives forgetting the direction?}\label{sec:start}
Consider a triangle with stationary masses $(0.2,0.2,0.6)$ and off-diagonal rate rows $(3,2),(2,4),(1,1)$, in increasing destination order. Its first edge carries fluxes $0.6$ and $0.4$. Shuffling the two endpoint labels of every observation makes its chronological likelihood ratio identically one. Yet a second set of shuffles, now with two independent legs meeting at an unobserved midpoint, is sensitive to the circulation: on a triangle, the probability that the two endpoints coincide suffices once the one-leg pair table is known. In a larger network returns through other states can counterfeit precisely that signal on a specified edge. The distinction between these two examples organizes the article.

Throughout, $Q$ is a finite, irreducible, time-homogeneous row generator. Write $\pi$ for its stationary probability column, $\Pi=\diag(\pi)$, $s_i=\sqrt{\pi_i}$ and $W=\diag(s)$. At a known exponential rate $z>0$ let
\[
 T_z=z(zI-Q)^{-1},\quad R_z=\Pi^{-1}T_z\T\Pi,\quad
 L=WQW^{-1},\quad K_z=WT_zW^{-1}.
\]
These are obtained by integrating the semigroup against $z e^{-zt}$. At a true middle state $k$, the past and future endpoints have independent laws $R_p(k,:)$ and $T_q(k,:)$ at the respective rates $p,q$. A nondisturbing read depends only on $k$. Unless stated otherwise $p=q=z$, elapsed times and endpoint order are discarded, and endpoint labels are physical names. Counts refer to independent stationary preparations, not overlapping clips from a single path. On edge $ij$ let $f=\pi_iQ_{ij}$, $b=\pi_jQ_{ji}$, $J_e=|f-b|$ and $E_e=(f-b)\log(f/b)$. Set $E_e=0$ at two zeros and $+\infty$ at exactly one zero. Total production is $\sigma=\sum_{i<j}E_{ij}$. No heat attributed separately to unresolved reservoirs is measured. Where a minimax rate is asserted on a compact positive box, the box contains all off-diagonal rates between two fixed constants $0<a<b<\infty$. The final direct-edge test does not assume such a box.

There are two related experiments. For the \emph{calibrated two-arm} instrument a separate one-leg arm supplies a frame of reference at the same speed, not a time arrow. Its split pair table is $J=\sym(\Pi T_z)$, with half the mass of a distinct pair assigned to each ordering and a diagonal return left intact. Thus $J\one=\pi$. In the two-leg arm a fixed row-stochastic $n\times r$ table $C$ emits a middle symbol. Put $D_c=\diag(C_{:c})$. The corresponding split table is $J_c=\sym(\Pi T_z D_c T_z)$, with its unconditional mass, not a distribution normalized within that symbol. Decompose $K_z=S+A$ into symmetric and skew parts. Then
\begin{equation}
 S=W^{-1}JW^{-1},\qquad G_c=S D_cS-W^{-1}J_c W^{-1}=A D_c A\T,\qquad
 \sum_cG_c=AA\T. \label{eq:gram}
\end{equation}
Expansion of $(S+A)D_c(S+A)$ proves the identity: the cross term is skew. A second arm alone does not supply $S$. In a \emph{one-arm name-or-erasure} instrument a state $k$ can report only its own name or erasure. Capture probability may be unknown. Keep the unconditioned endpoint data, including erasures. These conventions must not be exchanged silently.

Figure~\ref{fig:camera} contrasts the records available in the two experiments.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/camera.pdf}
\caption{\textbf{Two cameras, two kinds of data.} In A, independent one-leg records supply the symmetric reference; the second arm retains a midpoint symbol as well as unordered endpoints. In B, a six-state program pools four endpoint names into one color $o$ while allowing only two middle names; $\varnothing$ denotes an erased middle. The diagram shows the observation scheme, not measured paths.}\label{fig:camera}
\end{figure}

Sections~\ref{sec:bits}--\ref{sec:clock} ask what a fixed camera can identify for all generators, and what a privately drawn camera can identify for each fixed generator. Sections~\ref{sec:uncal} and \ref{sec:time} remove calibration or change the clock symmetry. Sections~\ref{sec:killed}--\ref{sec:prices} deal with a genuinely physical null: a particular edge balances although the rest of the network may dissipate. The intermediate observable is a sampled skew; the physical target comes from a killed resolvent. Our positive tests never infer which endpoint came first at equal clocks.

Mixtures of fully observed, ordered three-position trails admit spectral recovery under nondegeneracy assumptions \cite{gupta}; random orientation here indeed gives a chain/reversal mixture. The contractions in \eqref{eq:gram} need not satisfy such assumptions. Thermodynamic bounds from time-symmetric observations and from resolved waiting-time snippets are established \cite{skinner,meer}. Our problem fixes the observing alphabet, discards durations, and requires a specified physical edge. Full stationary occupation vectors \cite{occup} retain different information. We do not infer previously unknown steady heat from every symmetric time series.

\section{One midpoint bit after the dynamics are fixed}\label{sec:bits}
For full midpoint names \eqref{eq:gram} supplies the outer product of each physical skew column, so each nonzero column is recovered up to sign. Skew symmetry forces the same sign on the two ends of every nonzero entry. All component sign choices preserve the Grams; physical feasibility is checked after inversion. For a fixed generator and speed, a tricolor table with an absolutely continuous law on the interior of its row simplices already gives this conclusion almost surely: compress two independent diagonals to $H=\operatorname{im}A$ and whiten the total Gram there. A generic first compression has simple spectrum (add independent projected-coordinate outer products with successively small coefficients). In its eigenbasis an entry of the second compression vanishes identically in its paint variables only when every projected coordinate has zero product on that pair. Consequently alignment of the second compression ties the signs on the support of each projected coordinate. The binary result is subtler because it uses skewness of the competitor, not two independent contrasts. The use of Galois permutations to propagate nonvanishing between eigenlines has a precedent in \cite{emmrich}. Here the group acts separately on nonorthogonality blocks, and skewness ties the signs even when the coupling between blocks is the only one present.

\begin{lemma}[Physical-column rigidity]\label{lem:frame}
Fix a real skew matrix $A$, of any rank. For almost every $d\in(0,1)^n$, the skew $B$ with $BB\T=AA\T$ and $BDB\T=ADA\T$, $D=\diag(d)$, constitute exactly the physical-component sign orbit of $A$.
\end{lemma}
\begin{proof}
On $H$ both matrices are invertible, vanish on $H^\perp$ and $B=AU$ with $U$ orthogonal. Put $h_j=P_He_j$ and $F=\sum d_jh_jh_j\T$. Then $UF=FU$. At simple spectrum $U$ is a sign on each eigenline, so $U=U\T$ and skewness gives $AU=UA$. It remains to tie these signs in physical coordinates.

Partition the nonzero $h_j$ by connectedness of nonorthogonality. Their spans $V_c$ are orthogonal. In each block the roots of the characteristic polynomial of its weighted frame over the complex rational function field in the weights admit all permutations; different blocks admit independent permutations. Here are details. Choose a basis $b_1,\ldots,b_t$ with connected initial segments by appending an outside vector nonorthogonal to the current span (otherwise the original list disconnects). For the first $j$ vectors work in their span. The monic polynomial $\det(XI-\sum_{i\le j}d_i b_i b_i\T)$ is multiaffine in the weights and homogeneous of total degree $j$. A monic factorization over the rational function field descends to the polynomial ring. A variable occurs in only one factor, and at zero both factors are powers of $X$. A variable-free factor $X^a$ is ruled out by positive definiteness at positive weights. Variables in different factors would force the coefficient of $d_i d_k X^{j-2}$ to be $\|b_i\|^2\|b_k\|^2$ by specializing to one variable at a time, whereas the determinant subtracts $(b_i\T b_k)^2$. Connectedness excludes such a partition. Thus the group acts transitively. At $d_j=0$ there are the old simple nonzero roots and a simple zero. In the previous splitting field each has a unique formal power-series lift. Automorphisms of the old roots act coefficientwise on the lifts, yielding an embedded $S_{j-1}$ fixing the lift of zero. Transitivity now gives $S_j$ by orbit-stabilizer. The base is $j=1$. Specialize extra redundant weights to zero and lift back the simple roots in the same manner. To act on one block alone specialize the other blocks at constants with mutually disjoint simple nonzero spectra (scale each block separately), then lift their weights back. The constant roots remain fixed under the embedded group.

At a root $\lambda$, $\operatorname{adj}(\lambda I-F_c)$ is the eigenprojector times the characteristic derivative. If $A_{cc}\ne0$, some off-diagonal eigenprojector product $P_a A_{cc}P_b$ is nonzero since the diagonal products are rank-one skew compressions. Permuting roots makes a fixed nonzero ambient coordinate of the corresponding adjugate product nonzero for all distinct ordered pairs. The product over its orbit is symmetric and nonzero, hence a nonzero polynomial in the weights. For $A_{ce}\ne0$, $c\ne e$, use independent permutations to reach all pairs. Exclude these finitely many zero sets, discriminants and interblock spectral coincidences. Commutation with $A$ ties every line in each internally coupled block and across each nonzero cross-block. Even a block with zero internal compression must couple somewhere since $A|_H$ is invertible. Thus each $h_j$ is in a single sign sector and $Be_j=\pm Ae_j$. Skewness ties signs on each physical component, and the converse is direct. Rank zero is immediate.
\end{proof}

There is a certificate not requiring algebraic eigenlines in the observed data. Write $G_I=\sum_c G_c=AA\T$ and $G_D=ADA\T$. On $H=\operatorname{im}G_I$ set $F=P_H D|_H$, $J_* =G_D G_I^{-1}$ and solve $XF=J_*X$ for skew $X$, extended by zero off $H$. Generically this linear space is exactly the span of the restrictions $A_C$ to physical components: write $X=AV$ and repeat the preceding proof for arbitrary real diagonal multipliers instead of signs. Conversely each $A_C$ is always an intertwiner. Test the union support of a basis. If each connected block has restriction space of dimension one, normalize its line by the trace of the corresponding total Gram block, enumerate signs and check both Grams. With consistent data the true blocks belong to these lines; the Gram fixes the norm. Failure means inconclusive, not ambiguous. If $r_A=\operatorname{rank} A$ and $k$ counts its nonzero components, a maximal minor of the linear constraint on $\bigwedge^2 H$ has degree at most $R=\binom{r_A}{2}-k$ in $d$. Uniform independent sampling from $M$ allowed levels fails this certificate with probability at most $\min(1,R/M)$ by the polynomial zero bound.

For each choice keep only physical
\[
 Q'=zW^{-1}\{I-(S+B)^{-1}\}W.
\]
A nonzero skew component annihilating $s>0$ needs at least three states. Up to five states a generic bit therefore recovers the generator up to reversal at one clock. At six a second clock can be necessary (Section~\ref{sec:clock}). For fixed $Q$, the first fiber outside the exceptional paint set is a fixed finite list independent of $d$. To distinguish its targets at a second speed $q$, a single accept frequency suffices:
\[
 b_Q(d,q)=\sum_{ijk}\pi_i (T_q)_{ij}(T_q)_{jk}d_i^2d_jd_k^2 .
\]
This is a symmetric randomized read: reuse the middle bit and accept the endpoints with factors $d_i^2,d_k^2$. Each monomial labels its middle by the odd exponent, its unordered endpoints by the remaining exponents. Identical polynomials for all $q$ imply identical folded tensors; taking a random endpoint with the middle gives the one-leg traffic, and $(i,j,i)$ returns give products. Their leading high-frequency coefficients give $f+b$ and $fb$. Thus for a target-distinct pair the difference is not identically zero. Clearing two squared denominators gives degree $\le4(n-1)$ in $q$ and $\le5$ in $d$. For $h$ unlike-target pairs, generically some point of any $4(n-1)h+1$ distinct positive-node grid separates all pairs. Select the largest minimum predicted gap and acquire only this one frequency. A continuous second rate also succeeds almost surely. On $M$ discrete levels overall failure is at most $\min(1,(R+5h)/M)$. None of these bounds lower-bounds the observable gap: in a six-state example even $q=50$ requires over $474$ million compressed second-clock bits for balanced error $\le 0.1$ by the smaller directional Bernoulli KL and Pinsker.

\section{The cost of a preassigned palette}\label{sec:palette}
Let $r^*(n)$ minimize the symbol count over one fixed table and some finite, preannounced grid of equal-leg speeds, requiring all unordered flux pairs for \emph{every} irreducible $Q$. The following characterization is of an individual table, not merely generic parameter counting. Take rows $z_i^\mathsf T$ of any full-column basis $Z$ for $\ker C\T$ and write $d=n-\operatorname{rank} C$. A quadric is row-null if $z_i\T H z_i=0$ for every $i$; use transpose, not Hermitian transpose, over $\mathbb C$.
\begin{theorem}\label{th:palette}
Assume there is neither (R) a nonzero real row-null symmetric form with both inertia indices at most two, nor (I) a nonzero complex row-null symmetric form of rank at most three. Then every squared $A_{ij}$ is fixed by a one-rate film, and $2n-5$ distinct positive rates suffice for all kinetic flux pairs when $n\ge4$. For $d\ge4$ these conditions are necessary: a failure gives positive generators with identical data at every rate, but a balanced physical edge in one and positive production on that edge in the other.
\end{theorem}
\begin{proof}[Proof of sufficiency at one rate]
For another skew factor $B=AO$ as above, $O$ commutes with every compressed $D_c$, and $AO=O^\mathsf TA$. Both $A$ and the compressions preserve the sectors of $O+O^\mathsf T$. On a nonreal sector write $O=\cos\theta I+\sin\theta J_0$, $J_0^2=-I$. The compressions commute with $J_0$ and $A$ anticommutes; this sector cannot have real dimension two since an invertible planar skew commutes with $J_0$. Choose two independent complex $+i$ eigenvectors $a,b$. Their span is totally isotropic for every bilinear mask since $J_0$ is orthogonal. Thus $a\circ a,a\circ b,b\circ b$ are complex combinations of the columns of $Z$, corresponding to linear forms $P,M,N$ on Gale coordinates. $PN-M^2$ is row-null of rank at most three, nonzero since at $z_i+z_j$ it is $(a_i b_j-a_j b_i)^2$ for some independent rows. This contradicts the exclusion of (I).

Only two sign sectors remain. If an entry square changes, both sector skews have nonzero $ij$ entry. The projections of $e_i,e_j$ are independent in each sector. In orthonormal bases of their projected two-planes let $u_k,v_k$ be the two coordinate rows on state $k$. Mask orthogonality means each entry of the row-indexed $u_kv_k\T$ lies in $\operatorname{col}Z$. Write it $T(z_k)$ with $T$ real linear into $2$-by-$2$ matrices. Its determinant vanishes on the rows, not at $z_i+z_j$. The determinant on this real matrix space has inertia $(2,2)$, so its pullback is forbidden by (R).
\end{proof}

\begin{proof}[Physical realization of (R)]
A nonzero row-null form cannot be semidefinite on spanning rows. Up to sign its indices are $(2,2),(2,1)$ or $(1,1)$. Represent it as $\det T$ with image dimension at least three: respectively take all two-by-two matrices, symmetric two-by-two matrices, or upper triangular matrices with an independent off-diagonal variable. At each row factor $T(z_i)=u_i v_i\T$. At a zero take $v_i=0$ and a free $u_i$. The span of these matrices has dimension at least three; there is a pair with independent vectors on both sides (otherwise two independent left directions force all rights onto one line). We need a common normal to the two planes whose coordinates can all be made positive.

The rows sum to zero since $\one\in\operatorname{col}C$. Deleting one still leaves a spanning family. Among a remaining basis choose three independent tensors and a fourth basis member, possible since $d\ge4$. If all four are nonzero, both left and right ranks equal two and no three tensors are proportional. Partition the indices into an independent left pair and complementary independent right pair as follows. Start with independent rights $i,j$. If the remaining lefts $x,y$ are parallel, take left $i$ off their line, relabeling if necessary. Failure using either $(i,x)$ or $(i,y)$ forces rights $j,x,y$ parallel. If left $j$ is on their left line, three tensors are proportional. Otherwise interchange $i,j$ to contradict independence of the first rights. If the fourth tensor is zero, choose its free left off the left line of the third tensor complementary to two independent rights. Avoid finitely many forbidden lines for all deletions.

Scale each left by a positive $t_i$ and its right by $t_i^{-1}$. Each indicated partition contributes to the four-row determinant of the joined columns $[U,V]$ with its own Laurent monomial. Generic scalings therefore keep rank four after every deletion. No $e_i$ belongs to the column span. A common normal $h$ avoids every coordinate hyperplane. Reflect rows of both planes by $\diag(\operatorname{sign}h)$, taking $s=|h|/\|h\|$ as positive unit normal; all masked orthogonalities persist. For each mask $D_c$, every entry of $U^\mathsf T D_c V$ is a weighted sum of a column of $Z$, hence is zero by $C^\mathsf TZ=0$. The two planes are orthogonal since the masks sum to $I$. Orthonormalize each, retaining an overlapping nonzero minor. Let $J_U,J_V$ be the associated skew quarter turns, extended by zero, and put
\[
 L_\pm=-\lambda(I-ss\T)+\eta(c_1J_U\pm c_2J_V),\qquad Q_\pm=W^{-1}L_\pm W .
\]
For small $\eta>0$ these are strictly positive off-diagonal generators with stationary masses $s_i^2$. Their symmetric resolvents agree and the skew on one plane reverses. On a plane with turn $J$ and signed coefficient $a$, the resolvent is $z[(z+\lambda)I+aJ]/[(z+\lambda)^2+a^2]$. Its symmetric part is even in $a$, and its skew part changes sign. Mask orthogonality therefore kills all cross terms at every speed, irrespective of the two plane frequencies. Choose $c_1,c_2$ to cancel the common edge in one sign but not the other.
\end{proof}

\begin{proof}[Physical realization of (I) in the absence of (R)]
A rank-one form cannot disappear on spanning rows. A rank-two complex form factors; suitable real parts of its factors give a nonzero real row-null product, impossible here. Write a rank-three complex form $PN-M^2$ with independent forms. Factor each symmetric rank-at-most-one evaluation as $(a_i,b_i)\T(a_i,b_i)$. The resulting complex plane $E=\operatorname{span}(a,b)$ is isotropic for all masks and for the ordinary bilinear dot product. A Hermitian-orthonormal basis has four mutually orthogonal real and imaginary directions. Their real span $H$ contains no $e_i$: otherwise take $c\in E$ with $\Re c=e_i$. Isotropy gives $\Im c_i=0$, so all $c_j^2$ are real. Complete $c$ to a basis, giving transformed independent forms $P',M',N'$ with $P'$ real. The imaginary part of $P'N'-(M')^2$ is a sum of two real products, hence a forbidden balanced real form if nonzero. Otherwise the form itself is real, indefinite of rank three, also forbidden. Reflect as before to get a positive stationary normal. For Hermitian-orthonormal $a,b$ let $\Omega=ab\T-ba\T$ and $J_\phi=\Re(e^{i\phi}\Omega)$. Its square is $-P_H/4$: twice the real and imaginary skew parts square to $-P_H$ and anticommute in the four orthonormal real directions. Also $\Omega D_c\Omega=0$, so $J_\phi D_c J_\phi\T$ is phase independent. Add $\eta J_\phi$ to the same symmetric drift. On $H$, the symmetric and skew parts of the resolvent are scalar multiples of $I_H$ and $J_\phi$ with scalars independent of $\phi$, since $J_\phi^2=-P_H/4$. On $H^\perp$ the resolvent is common and symmetric. Both observed arms are therefore constant in $\phi$ at every clock, but some $\Omega_{ij}\ne0$ and its phase can be made purely imaginary. This gives the balanced and driven edge.

At saturation $\eta=\lambda/\bigl(\max_{i<j}|\Omega_{ij}|/(s_i s_j)\bigr)$, the two fluxes on an aligned extremal edge are $\lambda\pi_i\pi_j(1\pm\cos h)$ for phase offset $h$. Off the finite set of extremal phases all rates are positive. At an extremal phase the positive stationary law and connected undirected traffic ensure irreducibility. Thus even the \emph{same} all-clock law can admit finite total production tending to infinity, with contribution $4\lambda\pi_i\pi_j\log(1/|h|)+O(1)$ per aligned edge. This is not a conclusion for every defective table.
\end{proof}

\subsection{From a resolvent to kinetic coefficients}\label{sub:interp}
Let $\ell=n-1$, $\chi(z)=\det(zI-Q)/z$ monic. Denominators divide $\chi$, including at multiple poles, and $T_0=\one\pi\T$ by the simple stationary mode. For $B=\skw(\Pi T_z)$ the two desired coefficients for $i\ne j$ are
\begin{equation}
 2[z^{\ell-1}](J_{ij}\chi)=f+b,\qquad
 4[z^{2\ell-4}](B_{ij}\chi/z)^2=(f-b)^2. \label{eq:interpolate}
\end{equation}
The exponents are upper degrees, allowing zero coefficients. The division by $z$ uses $B(0)=0$, and the high-frequency expansion is $T_z=I+Q/z+O(z^{-2})$. To recover $\chi$ use $\tr T_z=1+z\chi'/\chi$ at $\ell$ nodes. If distinct monic polynomials agree in log derivative there, their difference $H$ has degree $<\ell$ and $(H/\chi)'$ vanishes there. The first $k$ Wronskians of $(z^j/\chi)'$, $0\le j<\ell$, are
\[
 (-1)^k\Big(\prod_{j=0}^{k-1}j!\Big)\frac{\chi^{(k)}}{\chi^{\,k+1}} .
\]
Adjoin the constant $1$ before differentiation, multiply the resulting columns by $\chi$, and expand on the monomials. Each negative real root and each conjugate pair with negative real part gives a factor with positive coefficients, so the numerator is positive at positive arguments. Nonvanishing initial Wronskians bound the number of zeros counting multiplicity by $k-1$ for a nonzero combination of the first $k$ functions (divide by the first, differentiate and apply Rolle inductively). This gives a nonsingular linear system for the monic coefficients. Interpolation at $2\ell-3=2n-5$ points gives \eqref{eq:interpolate}. No pole fitting or reconciliation of signs across speeds occurs. This completes the grid assertion of Theorem~\ref{th:palette}.

If both $\tr T$ and $\tr T^2$ are measured, $h=\chi'/\chi=(\tr T-1)/z$ and $h'=-(\tr T^2-1)/z^2$. The equations $\chi'=h\chi,\ \chi''=(h'+h^2)\chi$ give double zeros in the same uniqueness proof: $\lceil\ell/2\rceil$ nodes suffice. Fewer cannot recover an ordered open set of $\ell$ distinct negative eigenvalues even for symmetric generators (perturb the contrast eigenvalues of an interior complete graph, then use invariance of domain). Necessity is for the two \emph{traces}. Given full split $J$ and $Z_2=\sym(\Pi T^2)$, $J'=(J-Z_2)/z$. The leading coefficient of $\chi J$ is known, so Hermite interpolation at these same nodes gives the entire symmetric two-time resolvent and by Laplace uniqueness the symmetric semigroup, not its orientation.

\subsection{Counting the symbols}
Let $m_\#(d)$ be the minimum number of real vectors whose intensities $|z_i^\mathsf T x|^2$ distinguish every complex $d$-vector up to phase and conjugation. Writing $x=u+iv$ identifies $uu\T+vv\T$ up to $O(2)$ factor ambiguity. Differences of two such matrices are exactly the symmetric forms with both inertia indices at most two, by the spectral theorem. This is the balanced-kernel criterion \cite{dan}.
\begin{theorem}\label{th:count}
For $n\ge9$, $r^*(n)=n-\max\{d:m_\#(d)\le n\}$.
For $n=5,\ldots,18$ the successive costs are
\[
 3,\ 3,\ 4,\ 5,\ 5,\ 6,\ 7,\ 8,\ 9,\ 9,\ 10,\ 11,\ 12,\ 12.
\]
For $n\ge10$, $\lceil(2n-3)/3\rceil\le r^*(n)\le n-\lfloor(n+6)/4\rfloor$.
In particular $\limsup_{n\to\infty}r^*(n)/n=3/4$. At $n=19$ the alternatives $12$ and $13$ remain open.
\end{theorem}
\begin{proof}
For $d\ge4$ select $d-2$ independent rows spanning $V$. Forms zero on $V\times V$ have dimension $2d-1$; both indices are at most two since a three-dimensional subspace meets $V$. If $n\le3d-4$ the remaining constraints leave a nonzero such form. Hence $m_\#(d)\ge3d-3$. Start with a retrieving frame. Its exclusion of (R) is open by compactness of normalized balanced forms. The projective dimension of rank-$\le k$ symmetric forms is $kd-k(k-1)/2-1$. For each, a projective row in its null locus has dimension $d-2$. Incidence and projective closedness make avoidance generic for $n\ge kd-k(k-1)/2$. Perturb in the real open good set to avoid (I) using $k=3$, and to retain spanning after every deletion. Real rows are Zariski dense. A normal $w$ to the columns with no zero coordinates now exists; rescale rows by $w_i$ to balance their sum without altering either exclusion. In $\ker Z\T$ choose basis $[\one,E]$. To the all-$1/r$ table add a small multiple of $[E,-E\one]$; it is positive stochastic with the desired nullspace. Conversely Theorem~\ref{th:palette} forces exclusion of (R) at nullity at least four. At nine a nullity of four is attainable, so smaller dimensions cannot improve the optimum for $n\ge9$. Generic avoidance for $k=4$ gives $m_\#(d)\le4d-6$ \cite{evans}. This concerns the optimum, not each table. In a 19-row, six-dimensional Gale example the real null pencil is $\Re(PR-M^2),\Im(PR-M^2)$ in three complex coordinates. Its nonzero real members have signature $(3,3)$, but two complex members have rank three; the phase family defeats this specific 13-color table.

For small nullities a constructive upper uses only labeled returns. Measured diagonals of \eqref{eq:gram} give $Y=F C$, $F_{ij}=A_{ij}^2$, $F_{ii}=0$. A symmetric homogeneous solution is $ZHZ\T$. Hollowness kills it if the row outer products span $\operatorname{Sym}(d)$. When $\binom{d+1}{2}\le n$ use anchor rows $-(d-1)e_i$, rows $e_i+e_j$ and zero padding. Their outer products span, and their sum is zero. Give each pair and padding row a separate deterministic color, each anchor a uniform choice over incident pairs, then postmultiply by a positive invertible stochastic table. This gives $r=n-d$. Nonreturns may be a single flag, but their count must remain. Alternatively use $n-2$ colors with every $n-2$ rows independent. At $i\ne j$ only $k\notin\{i,j\}$ contributes to $(G_c)_{ij}$, so invert those paint rows for each $A_{ik}A_{jk}$. Missing diagonals follow since each column Gram annihilates $s$. This full-column design at five needs only one clock. A bit marking one named center, together with the labeled returns, supplies every square incident to that center. For a predeclared set of target edges it suffices to name a vertex cover of that set and pool the remaining middle names. This is not a binary all-edge design.

The small lower bound outside the nullity-four converse is the five-state binary table. Seek perpendicular two-planes in $\one^\perp$ orthogonal also for its mask $D$, with overlapping nonzero row minors. For five distinct entries take two eigenvectors of compressed $D$ for each plane: components are proportional to $1/(d_i-\lambda)$, one root of $\sum 1/(d_i-\lambda)$ per gap, so all Cauchy minors are nonzero. With one repeated pair take two quotient eigenvectors on group constants and the complementary plane spanned by the pair contrast and the remaining quotient eigenvector. With two repeated pairs take two quotient eigenvectors and one contrast from each pair. In a triple choose orthogonal contrasts $w,w'$ nonzero on a common coordinate. For $3+1+1$ put one quotient eigenvector with each of $w,w'$; for $3+2$ put the second group's contrast with $w$, the group-mean contrast with $w'$. A cross-group pair has both minors nonzero. The quotient interlacing equation weights the terms by group size. With four identical rows use a two-plane perpendicular to $w$ in their contrast space, and $w$ with the fifth-against-four contrast. Choose $w$ neither perpendicular to the cross product of two projected quadruple coordinates nor to their difference. This also works for constant paint. Realize the two planes as in the converse with uniform stationarity. At six with two colors, seven with three, and eight with four, nullity $\ge4$ and the elementary $n\le3d-4$ obstruction applies. The small upper at eight is the return construction.

Dan's nine-direction Lorentzian design and the elementary lower give $m_\#(4)=9$ \cite{dan}. In dimension five, thirteen constraints leave a two-dimensional null pencil whose middle eigenvalue changes sign at antipodes; some member has both indices at most two. Thus $m_\#(5)=14$. More generally, at $d\ge5$ the complex symmetric rank-$\le4$ variety has projective dimension $4d-7$. Slice it by a generic real linear space to a smooth complex curve avoiding rank three (codimension $d-3\ge2$ in the variety). On each unbalanced real circle of the slice the normalized form with more positive than negative eigenvalues fixes its sign continuously. A transverse hyperplane cuts that circle evenly; nonreal intersections occur in conjugate pairs. Odd degree forces a balanced member in the complementary space, and approximation and compactness extend this to every such space, possibly at lower rank. The degree is $\prod_{j=0}^{b-1}\binom{d+j}{b-j}/\binom{2j+1}{j}$, $b=d-4$; it is odd iff $d\equiv\pm b\bmod 2^{\lceil\log_2(2b)\rceil}$ \cite{fried}. For $d=2^t+2$, $t\ge2$, this is odd. With at most $4d-7$ rows the projective nullspace contains a complementary space, giving $m_\#(d)=4d-6$ along this subsequence, starting with $m_\#(6)=18$. Restriction to a hyperplane perpendicular to one measuring row gives $m_\#(d+1)\ge m_\#(d)+1$. The finite list, bounds, upper limit and unresolved question $m_\#(7)=19$ follow.
\end{proof}

Figure~\ref{fig:palette} distinguishes the resolved costs from the first unresolved one.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/palette.pdf}
\caption{\textbf{How many middle symbols must be installed in advance?} Solid points are exact optima for a fixed table and a preassigned grid. At nineteen states, open circles mark two possibilities, not two attained minima. On the right the state-count axis is logarithmic: $n=4d-6$ and $r^*=n-d$ for $d=2^t+2$; the dashed reference is $3/4$. These are discrete state counts, not a limit for all $n$.}\label{fig:palette}
\end{figure}
\FloatBarrier

\paragraph{Two checks on the signature condition.}
The passage to balanced \emph{real} signature can be seen without a degree formula in dimension six. The projectivized balanced rank-four stratum in $\operatorname{Sym}(6)$ has codimension three (the Schur block on the two-dimensional kernel); its boundary of rank at most three has codimension at least six. The parity of transverse intersections with a projective 3-space avoiding the boundary is invariant under deformation. Indeed a transverse homotopy, perturbed relative to its ends, misses the boundary and gives a compact one-manifold with the specified endpoints. Test the linear family
\[
 aI_6+\diag\bigl(2(xA+yB+zD),\;xP+yR\bigr)
\]
with $P=\diag(1,-1)$, $R=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$, $H=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ and $(A,B,D)=(P\otimes I,R\otimes I,H\otimes H)$. The three top matrices anticommute and square to $I$, so the two middle eigenvalues are $a\pm\sqrt{x^2+y^2}$. Only $[a:x:y:z]=[0:0:0:1]$ is balanced, transverse because the normal map is $(a,x,y)\mapsto aI_2+xP+yR$. A disjoint 3-space would have parity zero. This proves that \emph{every} four-dimensional real linear subspace of $\operatorname{Sym}(6)$ contains a nonzero form with both inertia indices at most two.

An explicit 19-row example mentioned above can be specified by four integer columns $u,v,x,y$. Read the following rows of Table~\ref{tab:gale} down the left half first, then down the right:
\begin{center}\begin{minipage}{\linewidth}\centering\captionsetup{hypcap=false}\captionof{table}{Integer columns defining the 19-state witness; read down each half in turn.}\label{tab:gale}\scriptsize\begin{tabular}{rrrr@{\qquad}rrrr}\toprule$u$&$v$&$x$&$y$&$u$&$v$&$x$&$y$\\\midrule
5631&-529&-3680&729&-2276&-1572&-1024&-6844\\
-3232&5472&-2560&928&-328&-2248&2176&520\\
-3559&-4695&-1440&-1841&-344&-216&-2048&-1128\\
-2533&459&-2272&797&4717&1853&-32&411\\
328&2248&6016&-520&3315&2851&-2144&517\\
-2311&137&-2464&1775&2220&108&1024&564\\
660&-2092&-3712&140&-1304&3944&0&-1704\\
-3025&2847&3488&3113&172&-1940&1024&2612\\
12&-4916&1664&5588&-1408&-640&2176&-640\\
3265&-1071&3808&-5017&&&&\\
\bottomrule\end{tabular}\end{minipage}\end{center}
Let $a=u+iv,\ b=x+iy$; take the real and imaginary parts of $a^2,ab,b^2$ coordinatewise for the six Gale columns. Their sums vanish by the equal orthogonal column norms. Evaluation of the 21 quadratic monomials on these rows has rank 19 modulo 1009 (ordinary Gaussian elimination), with the two independent real and imaginary parts of $PR-M^2$ identically zero. Thus these span the whole nullspace even over $\mathbb C$. The determinant of their real pencil with coefficients $(h,j)$ is $-(h^2+j^2)^3/16$; on the parameter circle inertia is constant and reverses at antipodes, forcing $(3,3)$. Its two complex directions $(1,\pm i)$ have rank three. Realize the balanced $Z$ by the positive-table construction above. In this example two positive physical chains with uniform masses agree on all 2,660 folded one- and two-leg cells at $q=3$ by exact rational computation. On edge $01$ their unsigned currents are $2521026157/65846767612$ and zero. The plane construction proves equality at every rate, not just the checked one. Passing real conjugate retrieval alone can therefore fail to decide a physical edge. This one table does not determine the optimum at nineteen states.

At five, let $P=I-\one\one\T/5$ and let $J_0$ range over orthogonal complex structures of $\one^\perp$ extended by zero. Generators $-5P+\sqrt{5/3}J_0$ all have symmetric semigroup $\one\one\T/5+e^{-5t}\cos(\sqrt{5/3}\,t)P$. Each $|(J_0)_{ij}|$ is bounded by the parallelogram area $\sqrt{3/5}$ of the projected coordinate vectors; equality is attainable on a chosen pair by placing it in one complex plane. Rotating away gives strictly positive rates approaching a one-way edge at fixed unmarked film and unbounded total production. If $n\le4$, the contrast space $s^\perp$ has dimension at most three. The two unmarked arms give $S$ and $A^2=\sym(K_z^2)-S^2$. In three dimensions the square of the cross-product matrix for an axial vector $u$ is $uu^\mathsf T-\|u\|^2I$; its trace supplies the norm and the rank-one term fixes $u$ up to sign. The lower-dimensional cases are immediate. Inversion thus gives the generator up to reversal at one speed.

\section{The price and the order of choosing a clock}\label{sec:clock}
A prescribed grid, a pilot-directed second rate, and one private draw answer different questions. Private means the fixed generator cannot be selected after seeing the realized draw. The estimator knows the clock and its table.

\subsection{Preassigned and adaptive speeds}
Let $L_{\rm pre}$ minimize the preassigned node count with unrestricted marks. For $n\ge7$,
\[
 \lfloor(n-3)/2\rfloor\le L_{\rm pre}(n)\le n-2,\qquad 2\le L_{\rm pre}(6)\le4 .
\]
For the upper take identity paint. Put $h=1/z$, $D=L(I-hL)^{-1}=U+V$ (symmetric plus skew), and $B_k=V_{:k}V_{:k}\T$. Since $D'=D^2$, the data give values and derivatives:
\[
 U'=U^2-\sum_k B_k,\qquad (V_{ij}^2)'=2\sum_k[U_{ik}(B_j)_{ik}+U_{kj}(B_i)_{jk}].
\]
Adjacent skew factors share a measured column. Use Hermite interpolation in \eqref{eq:interpolate} recovering $\chi$ by the repeated-zero argument. These derivatives need no duplicate acquisition.

For the lower fix $k$ rates $z_\nu$, $n\ge2k+5$. On four interface labels put $v=(1,-1,1,-1)$, $w=(1,1,-1,-1)$, $t=(1,-1,-1,1)$ (zero padding), $u=\one_{1:4}-4\one/n$. Split $\one^\perp$ into $\operatorname{span}(v,w)$ and its complement. Append disjoint orthonormal sets of $k$ contrasts on remaining labels to normalized $t$ and $u$, making strings $g_0,\ldots,g_k$ and $h_0,\ldots,h_k$. Let $H=-nP+\delta F$, $P=I-\one\one\T/n$, with $F$ joining consecutive string vectors symmetrically and $\delta$ small. For $p(x)=\prod_\nu(z_\nu-x)$ put $G=p(H)g_k\wedge p(H)h_k$, $D=c\,v\wedge w$, $a\wedge b=ab\T-ba\T$. The filtered endpoints have nonzero projections onto their starts independent of the nodes: only the top-degree path reaches the start. Choose $c$ to match one common interface entry. At $z_\nu$ the resolvent cancels a factor of $p$, leaving a polynomial of degree $<k$, so $G(z_\nu I-H)^{-1}$ kills the interface directions on its sector. The perturbed resolvent skew has the same kernel, by $\skw(R)=R^\mathsf T G R$ for $R=(zI-H-G)^{-1}$ and the resolvent identity. On the other sector the skew kills noninterface columns. Thus $Q_\pm=H+\eta(G\pm D)$ have common symmetric parts and identical column Grams at the prescribed nodes. For small $\eta$ both are physical with different edge currents. Tilt the common drift by $(c_0-1)(ww\T-vv\T)/2$. The two pairs formerly differing by cancellation now have symmetric rates $c_0$ and $2-c_0$. At $c_0=3/4$ the total gap is $2[E(3/4,\alpha)-E(5/4,\alpha)]>0$, where $E(r,\alpha)=(2\alpha/n)\log((r+\alpha)/(r-\alpha))$ and $\alpha$ is the nonzero amplitude. The tilt preserves the sector decomposition. On a bounded clock band one common perturbation scale suffices by compactness and the fixed path coefficient. A budget-dependent bounded grid of this size cannot yield vanishing worst error. Taking $c_0\downarrow\alpha$ makes the gap unbounded \emph{over matched pairs}, not for one fixed law.

At six there is already a single-rate alias. On two triples take triangle skew $J_3$, with $J_{01}=J_{12}=J_{20}=1$, $u=(1,-1,0)\T$, $H=uu\T$ and
\[
 F_\pm=\begin{pmatrix}J_3&H\\H&\pm J_3\end{pmatrix},\quad x=\eta/(q+nr),\quad
 T_\pm=\one\one\T/n+[q/(q+nr)](P+xF_\pm).
\]
Pad by zeros at larger $n$. These are exact $q$-resolvents of $Q_\pm=-nrP+\eta F_\pm(I+xF_\pm)^{-1}$, interior to any rate box containing the constant rate $r$ in its interior for small $\eta$. The skew column groups have disjoint support. All marks tie at $q$, including the individual column Grams. In the generators, not in the observed resolvents, the skew on edge $(0,3)$ is zero for the plus model and has magnitude $2\eta x/(1+2x^2+9x^4)$ by block inversion.

With a square-identifying table at the optimum palette, the first law gives at most $K=2^{\binom n2}$ sign assignments. An unlike-target pair differs on a rational film coordinate of degree at most $4(n-1)$ after cross multiplication. In any band some point of a $4(n-1)\binom K2+1$ grid separates every unlike pair; predict, choose, and sample only one. Thus exactly two adaptive settings suffice in the worst case at $n\ge6$, one at five. On a compact positive box this remains uniformly consistent with noisy data. Let $F_j$ denote raw laws at menu point $j$, $F_0$ the pilot and $g$ the traffic and squared-current vector. Given pilot $y$ and tolerance $e$, choose $j$ minimizing the largest target gap between models fitting $y$ to $e$ and within $2e$ at $j$. To see why noisy selection is valid, choose one pair $(P_j,R_j)$ per menu point and include the same pilot vector $y$ for all pairs. Let $F$ be the maximum over $j$ of $\|F_0(P_j)-y\|$, $\|F_0(R_j)-y\|$ and $\|F_j(P_j)-F_j(R_j)\|$, and let $G=\min_j\|g(P_j)-g(R_j)\|$. At $F=0$ every pair belongs to one common pilot fiber. One menu point separates all unlike targets in that fiber, so $G=0$. Pairwise agreement at different pilot laws would not suffice. The compact semialgebraic inequality \cite{basu} bounds it by $C(\max\text{ discrepancy})^\beta$ for some $\beta>0$. Taking maximizing pairs proves consistency using conditional concentration at the chosen setting. A uniform independent second speed also works in worst-case expected loss averaged over the draw: with $B=4(n-1)(K-1)$, $B+1$ separated bad speeds are impossible at zero discrepancy for any fixed truth. Apply the same compact inequality to the minimum of their separation and unlike-target gaps. Bad rates at tolerance $e$ are covered by $B$ intervals of length $O(e^\gamma)$. Neither argument promises a useful constant.

\subsection{What one bounded private dial can do}
Call a candidate \emph{regular at $q$} if each skew resolvent entry zero there is identically zero as a rational function. This is a screen on a proposed generator, not a new observation. There are at most $\binom n2\max(n-3,0)$ exceptional positive rates per fixed generator by the degree and the zero at zero.
\begin{lemma}
Two regular models with the same full-column film at a rate have identical unordered kinetic fluxes and full-mark films at every rate.
\end{lemma}
\begin{proof}
Write the whitened resolvents as $T_\pm=S+A_1\pm A_2$ with skew components supported on disjoint coordinate sets $U,V$. By regularity the cross skew block is zero at every rate for both. Expansion of $K_{q(1+t)}=(1+t)T_\pm(I+tT_\pm)^{-1}$ makes it zero in every power of $T_\pm$. Inductively $A_1 S^jP_V=P_U S^j A_2=0$. This holds at $j=0$. In the skew part of the $(j+1)$st power only odd-skew words survive, by pairing word reversals. Mixed words have a shorter bridge between unlike skew letters, zero by induction. In words with at least three identical skew letters neither end leaks across the coordinate partition, since the outside powers have length $<j$. In one-skew words only extreme placements contribute to the cross block, leaving $A_1 S^jP_V\pm P_U S^jA_2=0$. Adding and subtracting closes the induction. The cyclic spans generated by $S$ from $\operatorname{im}A_i$ are reducing spaces lying in their respective \emph{physical} coordinate sets. The two resolvents agree on one, transpose on the other and coincide symmetrically on the complement. Inversion and change of clock preserve this, hence all entry magnitudes agree.
\end{proof}
\begin{theorem}[One private dial]\label{th:dial}
On any compact interval $I\subset(0,\infty)$ of positive length a vector of binary paint polynomials $d(q)$ of degree at most $D_0=n(n-1)$ exists, staying inside any specified open calibration box in $(0,1)^n$. For each fixed generator, outside finitely many $q$ the two exact arms at that one dial value recover its unordered fluxes by a screened estimator. Any atomless private dial succeeds almost surely. This is not uniqueness of the unscreened fiber conditional on the observed design.
\end{theorem}
\begin{proof}
Failure of regularity or of the linear certificate of Section~\ref{sec:bits} is semialgebraic jointly in the generator and $(q,d)$. Stationarity, resolvents, square roots, ranks, support and nonidentically zero polynomials have finite polynomial descriptions with quantifiers. Each fixed-generator fiber is null by pointwise rigidity and the root count. Write a finite quantifier-free sign description; for each fiber discard polynomials identically zero in its design variables. The remaining zero sets cover the fiber: otherwise the signs would be locally constant on an open set of bad designs. The enlarged relation is semialgebraic with fibers of dimension at most $n$.

Take $D_0+1$ distinct joint anchors. Incidence with a common bad generator has dimension at most $D_0+(D_0+1)n<(D_0+1)(n+1)$. Its projection has lower-dimensional closure. With variable distinct clock anchors, degree-$D_0$ polynomial paints locally parametrize these joint anchors invertibly by Vandermonde interpolation. Choose a tuple off the exceptional closure inside the open set of admissible programs. Rational normalized coefficients are possible by openness. For every generator one anchor avoids every nonidentically specialized polynomial. Their compositions with the program are nonzero polynomials of uniformly bounded degrees. Outside their roots the true model passes the binary certificate and is regular at the selected clock. Enumerate the full-column sign orbit supplied by the certificate, retain only physical candidates regular at that same clock, and output their common target. The preceding lemma gives equality for any two retained candidates. Regularity can be tested on the rational coefficients of a candidate without a second observation. On a failed certificate or an empty retained list one may use a fixed default. The number of possibly bad clocks is bounded in terms of the program and $n$, independently of the generator.
\end{proof}
Sontag \cite{sontag} treats finite generic tuples of experiments for analytic response families; the one-draw conclusion here depends additionally on screened partial-transpose rigidity. No numerical coefficient table or conditioning bound follows. Nor can the screen be replaced by arbitrary feasible fitting: at $q=2$ take $T_\pm=\one\one\T/6+P/4+\frac1{60}\left(\begin{smallmatrix}J_3&H\\ H&\pm J_3\end{smallmatrix}\right)$, $H=P_3 U P_3$, $U$ interchanging two coordinates, $P_3=I_3-\one\one\T/3$ and $P=I_6-\one\one\T/6$. Since $J_3H=-HJ_3$ and $H^2=P_3$, the plus perturbation squares to a scalar on the two contrast planes. Its cross skew remains zero for all clocks. Flipping one triple at nearby rates produces a varying positive rival; at $q=2$ their total entropy gap is about $0.04970$. Aliasing persists on an interval for the fixed plus truth. Conditional honesty for both rivals at that clock forces expected interval diameter at least $(1-2\alpha)$ times their separation.

On a fixed complete rate box with $0<a<b<\infty$ at $n\ge6$, consider the expected absolute loss in a fixed edge's sorted fluxes (maximum coordinate loss), unsigned current, edge production, or total production. The minimax exact-film error for this program, taking the supremum over fixed generators \emph{after} averaging over the prescribed private law for each one, is $\Theta(p_*)$, where $p_*$ is its largest atom mass (zero if none). Uniformly finitely many bad roots give the upper; the six-state alias at the heaviest atom gives the lower, including at finite counts. For one private draw from an optimized $M$-point menu this is $\Theta(1/M)$, not the cost of $M$ acquisitions. With $N$ clips per arm and a uniform $M$-midpoint mesh of the program the upper is $O(M^{-1}+N^{-c})$ for some $c>0$. Normalize each composed polynomial by its supremum (zero polynomials impose no condition). For degree $\le D$ its sublevel below $t$ has length $O(t^{1/D})$ by interpolation at $D+1$ separated points and $O(D)$ components, hence mesh mass $O(t^{1/D}+1/M)$. Fit both empirical arms within $e=O(\sqrt{\log N/N})$ and maximize the minimum normalized margin. Superlevels remain closed when polynomials vanish identically. For two fits at margin $t$ the product $t\|\Delta g\|$ vanishes when the discrepancies and margin-constraint violations vanish. Compact semialgebraic comparison bounds this product by $C(2e)^\beta$. Choose $t=e^{\beta/2}$, charging failures at bounded loss. The comparison is applied to traffic and squared current, not to logarithms. Conversely give the string construction a repeated root of order $k$ at $z_0$, $n\ge2k+5$. Near $z_0$ the resolvent transfer from end to start has the factor $(z-z_0)^k$ by polynomial division as above. All full-mark cross-column changes are $O(|z-z_0|^k)$; on a compact positive family cell floors bound conditional joint KL by $CN|z-z_0|^{2k}$. A heaviest bin of width $cN^{-1/(2k)}$ has at least a constant times this mass. Choose its center before the private draw, use the fixed gap from the tilt and integrate only over the bin. This gives an additional $\Omega(N^{-1/(2k)})$ lower, not a product with the atom penalty.

\subsection{Accuracy with finite counts}\label{sub:risk}
In this subsection $n$ and the complete rate box $0<a\le Q_{ij}\le b<\infty$ for $i\ne j$ are fixed. Error means expected absolute error; for a sorted pair use maximum coordinate error. $N$ is per arm per acquired rate. On the full-column designs and the linear small-nullity designs of Section~\ref{sec:palette}, the grid inverse is Lipschitz between physical models for the traffic $t=f+b$ and squared current $v=(f-b)^2$. Indeed $\pi_i\ge a/(a+(n-1)b)$, the fixed Gram and interpolation systems have bounded inverse (for the trace use the continuous positive smallest singular value on the compact coefficient image), and denominators have no positive pole. Then $E=2t\sqrt{v/t^2}\atanh\sqrt{v/t^2}$ is Lipschitz by its series since $v/t^2$ stays below one. The sorted fluxes $(t\pm\sqrt v)/2$ pay a square root. Minimum raw-discrepancy fitting on the compact box gives $O(N^{-1/2})$ and $O(N^{-1/4})$ respectively, or simultaneous intervals by fitting all cells to a Bonferroni--Hoeffding width. For the matching lower bounds assume $n\ge3$, so a triangle exists, and add a small triangle circulation $\theta J_3$ to an interior uniform graph. Every positive folded cell changes by $O(\theta^2)$ because $\theta\mapsto-\theta$ is reversal; KL is $O(N\theta^4)$. At $\theta\asymp N^{-1/4}$ the flux split changes to first order, entropy to second. No such Lipschitz claim is needed for an arbitrary optimum-alphabet camera. In the six-state four-color ($n-2$) design, the direct inversion used off-diagonal Gram entries. Even with $10^7$ clips per arm at each speed, it gave infeasible edge estimates in 30 of 32 trials at speeds $1,2,4,8,16,32,64$ and in all 32 at speeds $1,\ldots,7$. These were not compact constrained fits.

The five-state single-clock trit also has these two sharp rates. With a full-spark three-column paint, write $x\in\R^6$ for the skew entries of the first four coordinates and recover the last column by $As=0$. The full-column Gram equations are linear in $xx\T$. A null lift has zero diagonal and zero entries for pairs sharing an index. Its three remaining complementary entries in order $(12,34),(13,24),(14,23)$ are proportional to $(1,-1,1)$: the column-five Gram cross equations at rows $(1,2),(1,3)$ give the two relations, since every $s_i>0$. The resulting matrix $H$ squares to $I$ and has inertia $(3,3)$; it vanishes in every contraction by alternation. Thus the pseudoinverse yields $Z=xx\T-\lambda H$. Compressing to the $+1$-space of $H$ in dimension three gives minimum eigenvalue $-\lambda$, recovering the lift Lipschitzly. The positive singular values are bounded below on the stationary compact set. Kinetic traffic and squared current after inversion are rational even functions of $x$ with a nonzero even denominator on valid models (multiply by the denominator at $-x$), hence rational in entries of $xx\T$. No current is divided out.

Allow instead \emph{one deterministic} rate $q_N$ with no speed cap and full marks, $n\ge6$. Optimizing over such $q_N$ gives sharp rates $N^{-1/6}$ for sorted flux or absolute current and $N^{-1/3}$ for edge or total production. In the derivative identities above, extrapolate $U(0)$ and $V_{ij}(0)^2$ by value minus $h$ times derivative; bias is $O(q^{-2})$. Scaled one-leg off-diagonal counts have error $O(\sqrt{q/N})$; reconstruct diagonals by $Us=0$. For $i,j\ne k$,
\[
 (B_k)_{ij}=U_{ik}U_{jk}-q^2(J_k)_{ij}/(s_i s_j).
\]
This cell requires two changes of label and has probability $O(q^{-2})$, giving error $O(q/\sqrt N)$ even with estimated marginals clipped at a positive floor. Structural zero entries remain zero. Clip intermediates to compact bounds. At $q\asymp N^{1/6}$ the traffic and squared-current error is $O(N^{-1/3})$. For $k$ distinct speeds proportional to $q$, Hermite extrapolation to zero similarly gives entropy $O(N^{-k/(2k+1)})$ and sorted $O(N^{-k/(4k+2)})$, upper bounds only.

For the converse the six-label alias has named gaps $\gtrsim 1/(q+nr)$ in current and $\gtrsim 1/(q+nr)^2$ in entropy. Total entropy requires checking cancellation. In the block inverse let $M=(I+xJ_3)^{-1}u,\ D=(I-xJ_3)^{-1}u$ and $d=1-x^2(u\T M)^2$. The forward/backward cross-block corrections to the common rate $r$ are $\eta(M_iD_j,D_iM_j)/d$ in the plus model, $\eta(M_iM_j,D_iD_j)/d$ in the minus model; diagonal blocks coincide up to transpose. Their total gap $\Delta$ is even analytic in $x$, zero at $x=0$. The $\eta^2$ coefficient cancels identically since $\|M\|=\|D\|$ and $\|MM\T-DD\T\|_F=\|MD\T-DM\T\|_F$. Writing $w=J_3u=(-1,-1,2)\T$, the coefficient at $x^2$ in the minus-model total minus the plus-model total is
\[
 \frac{16\eta^2}{n}\sum_{ij}\frac{u_iw_i u_j w_j}{r+\eta u_i u_j}
 =-\frac{64\eta^3}{n(r^2-\eta^2)} .
\]
Thus $\Delta/(\eta^3x^2)$ is analytic and nonzero near the origin; fix small $\eta$ for the same order total gap. At high $q$ the competing triangle experiment has per-arm raw KL $O(\theta^4/q^2)$: the first-order term is zero, second resolvent derivatives are $O(q^{-2})$, and positive full-mark cells at the interior base are $\gtrsim q^{-2}$. Taking $\theta=\min(\theta_0,c\sqrt q\,N^{-1/4})$ and comparing the two lower experiments proves the stated optimized orders.

There is a constructive bounded two-setting alternative using full-column marks. Let $\gamma$ be the third-smallest pilot skew-column length and $\delta$ the raw pilot error. Factor each estimated Gram by nearest rank-one positive approximation. For a true column $a_j$ the factor error up to sign is $O(\min(\sqrt\delta,\delta/\|a_j\|))$: compare the outer products on and perpendicular to the true line, using the square-root bound near zero. Omit the two smallest estimated columns, enumerate signs on the others, impose skew symmetry, and recover the only missing edge by $A\sqrt\pi=0$. Floor the symmetric pilot eigenvalues, invert, clip off-diagonals to the box, reset row sums and recompute stationarity. The true branch in this list of at most $2^{n-2}$ physical proxies is within $D=O(\delta+\min(\sqrt\delta,\delta/\gamma))$ of the generator. This follows by order-statistic comparison when $\delta\ll\gamma^2$ and the universal square-root bound otherwise. The symmetric resolvent is uniformly positive definite on the box, so every floored inverse is stable.

For a pair of proxies use its maximum full-column raw discrepancy $V$ on a fixed $2n-5$ witness grid. Ignore pairs with $V\le N^{-1/2}$. At the second rate maximize the minimum of the remaining discrepancies divided by their own $V$. A fallback grid of $4(n-1)\binom{2^{n-2}}2+1$ points certifies a positive fixed ratio: for each pair pick its witness coordinate. On the box denominators are bounded above and below, so being too small at $4(n-1)+1$ nodes would contradict the witness by interpolation. At least one point works for all. Select the least-discrepant proxy using fresh counts. Its full witness-grid discrepancy is $O(D+\delta_2+\delta+N^{-1/2})$ since the near-true proxy approximates all rates. Grid Lipschitzness then gives uniform entropy $O(N^{-1/4})$, sorted $O(N^{-1/8})$, improving to $O(N^{-1/2}),O(N^{-1/4})$ on $\gamma\ge\gamma_0>0$. At a fixed model, the finite population sign dictionary has a positive gap to all distinct witness films; exponentially small fixed-threshold errors suffice to discard wrong-target classes. Lipschitzness in generator entries then gives pointwise $O_Q(N^{-1/4})$ for both losses and $O_Q(N^{-1/2})$ when $\gamma>0$. This is not a uniform pointwise constant. In six-state simulations the 16-proxy, seven-trial-speed shortcut needed no 2,401-node fallback in 640 trials. At 140 million clips an optional guarded local fit gave median edge errors 0.02435 and 0.01047 on the two examples of Section~\ref{sec:trials}; it was not uniformly better than one fast clock.

One pilot may be weak even for entropy on a strongly driven edge. In the six-state anticommuting example above take the pilot with zero lower skew block and add $\theta\diag(0_3,J_3)$ to its resolvent. The last three column Grams move exactly quadratically; a return probability changes by $-\theta^2/6$. Yet $Q'=2T_0^{-1}\diag(0_3,J_3)T_0^{-1}$ gives edge-$01$ and total entropy slopes in $(-0.133,-0.131)$ and $(-1.429,-1.426)$ (rational log-series enclosures). At clock 3 the one-leg $00$ probability has derivative $-35427456000/110336145574660201\ne0$. On a known small half-interval of $\theta$ the pilot-only rate is $\Theta(N^{-1/4})$ by the return and the positive-cell KL bound; at 3 the inverse is locally Lipschitz and ordinary two-point testing gives $\Theta(N^{-1/2})$. This is not a converse against adaptive acquisition.

\section{A return bit and an unknown sensor}\label{sec:uncal}
The symmetric film has zero chronological KL by construction. Another observable, $\tau_q=q\sum_{ki}\pi_k T_{ki}\log(T_{ki}/R_{ki})$, is the scaled production of the \emph{directed sampled chain}. It is not $\sigma$ in general. Write $m_k=(T_k+R_k)/2=J_{k:}/\pi_k$, $d_k=(T_k-R_k)/2$, and let $r$ be the unconditioned probability that the two-leg endpoints coincide, regardless of their common name.
\begin{theorem}[Return deficit]\label{th:return}
With one-leg labels and just the unmarked two-leg equality bit,
\[
 H=\sum_k\|J_{k:}\|^2/\pi_k-r=\sum_k\pi_k\|d_k\|^2,\qquad
 \sigma\ge\tau_q\ge 2q\sqrt{2H}\atanh\sqrt{2H}\ge4qH .
\]
In particular $H=0$ exactly at reversible generators. For $n=3$ the same observations identify all unordered physical fluxes; for $n\ge4$ they need not identify even total production.
\end{theorem}
\begin{proof}
Conditional independence gives the identity. Reversibility of $T$ and of $Q$ are equivalent by resolvent inversion. Forward/backward path KL on a random exponential segment has expectation $\sigma/q$; retaining just endpoints contracts KL. For each row the Jeffreys divergence is $4\sum_i m_i x_i\atanh x_i$, $x_i=|d_i|/m_i$. Jensen bounds this below by $4v\atanh v$ with $v=\sum|d_i|$ and $v^2\ge2\sum d_i^2$ since $\sum d_i=0$. Average over $\pi$, use convexity of $\sqrt u\atanh\sqrt u$ by its positive series, and divide by two by stationary transpose symmetry.

At three $\skw(\Pi T)=tJ_3$, $w=t^2=H/(2\sum_i1/\pi_i)$. Thus $Q_\pm=q[I-(J\pm\sqrt w J_3)^{-1}\Pi]$ differ only by reversal. In fact with $V=\det J+w$ the physical mean and unsigned half-difference of edge $01$ are
\[
 m=-q\pi_0\pi_1[(\operatorname{adj}J)_{01}+w]/V,\qquad
 d=q\pi_0\pi_1\pi_2\sqrt w/V .
\]
Expand the determinant and adjugate, using $J\one=\pi$ and $\sum\pi=1$. Then $E=4d\atanh(d/m)$ is smooth in $m,d^2$ on a positive compact box. The triangle of Section~\ref{sec:start} gives $0.0810930$.

At four let $P=\one\one\T/4$, $S=P+(I-P)/2$ and $T=S+OJ_3 O\T/32$ padding the triangle by a zero row and column. Orthogonal $O$ fixing $\one$ leaves $J=S/4$ and $H=3/2048$ fixed ($r=893/2048$). At $q=7/3$, the identity and reflection normal to $(1,2,-1,-2)$ give minimum off-diagonal rates $41/148$ and $2491/11100$. The totals are $0.486639$ and $0.479674$ (disjoint enclosures from rational rates and the $\atanh$ series), edge $01$ gives $0.162213$ and $0.054826$. Permuting the triangle onto $123$ instead makes $01$ balance. Embed into larger systems by $\widetilde T=(1-h)\operatorname{diag}(T,I)+h\one\one\T/n$. Its generator is $\operatorname{diag}(Q,0)/(1-h)+qh(\one\one\T/n-I)/(1-h)$. The same equalities persist and the total gap tends to $4/n$ times the old gap. This is a lower bound for the single equality \emph{bit}, not the full second-arm pair.
\end{proof}

Neither unmarked arm alone universally tests balance at one fixed speed. Perturb an interior uniform complete generator by a small balanced skew triangle. $\sym T$, or separately the positive square root of $\sym T^2$ (symmetrize the square before taking its root), is a reversible resolvent of a valid positive generator by continuity. They need not correspond to the same reversible model.

For finite counts fit endpoint rows $V_k$ to an independent one-leg pilot. On a held-out one-leg pair $\{i,j\}$ score $g=V_{ij}+V_{ji}-(\|V_i\|^2+\|V_j\|^2)/2$. Then $\E g-r=H-\sum\pi_k\|m_k-V_k\|^2$. Compare its mean with a separate empirical two-leg return probability. Bounded-score and binomial concentration give a lower limit: pilot error enters with a nonpositive sign rather than an optimistic fitting bias. On a fixed positive box and fixed $q,n$, $H$ also bounds $\sigma$ above within a constant: for $\ell=(n-1)b$, uniformization gives $\|K^{-1}\|\le1+2\ell/q$, and $L-L^\mathsf T=qK^{-\mathsf T}(K-K^\mathsf T)K^{-1}$. With stationary and rate floors, $\sigma\le C\|L-L^\mathsf T\|_F^2\le C'H$. For $n\ge3$ the worst-case separation in production for testing reversibility is $\Theta(\eps+N^{-1/2})$, allowing independent arm laws within TV $\eps$ of clean. For the upper charge raw bias $\eps(\operatorname{osc}g+1)$ and the squared pilot error; for the lower the reversed-triangle perturbation from a reversible base changes entropy and raw TV by orders $\theta^2$, KL by $O(\theta^4)$, and the halfway contamination law ties at $\theta^2=O(\eps)$. With common independent endpoint misclassification on both arms the observed positive deficit still gives a lower floor: condition on a hypothetical likewise reported middle, subtract the within-report variance of the mean endpoint row, then contract each Jeffreys divergence. The zero equivalence is lost, e.g. for a constant endpoint camera. Unequal clocks can create a positive deficit at equilibrium.

\subsection{Learning the paint and pricing a weak channel}
For unknown stochastic paint form $G_{:c}=J_c\one$. Then
\begin{equation}
                  G=JC,\qquad C=J^{-1}G . \label{eq:cal}
\end{equation}
Indeed $G_{ic}=\sum_k\pi_k m_{ki}C_{kc}$. $J=W\sym(K)W>0$: stationarity contracts $L^2(\pi)$ by Jensen, so $\sym L\le0$ and $\sym K=K^\mathsf T\sym(K^{-1})K>0$. Hence even a deficient response table is learned, with no hidden permutation of physical names. When $C$ has full row rank the identity-mark joint table $U$ is recovered from $F=C^\mathsf T U$ by a left inverse. Joint, not conditional, tables are unmixed. Between box models with raw discrepancy $\delta$, \eqref{eq:cal} gives $\|\Delta C\|\le C_0\delta$ independently of its smallest singular value. Subtract the forward equations, obtaining $\|\Delta U\|\le(\|\Delta F\|+\|\Delta C\|\|U_2\|)/s_0$ when the first channel's smallest row singular value is $\ge s_0>0$. Comparing two pseudoinverses separately would spuriously lose another factor.

For $n\ge5$, fixed clock, $B\ge n$ possible symbols and a fixed positive box, minimax absolute error for \emph{sampled} $\tau_q$ over this margin class is
\[
           \Theta\!\left(\min\{1,(\eps+N^{-1/2})/s_0\}\right).
\]
The upper follows by minimum raw-discrepancy fitting and the resolved row cost below, which is Lipschitz in $U$ on the box. For the lower choose uniform $\pi$, a complete reversible resolvent $S=P+c(I-P)$, $P=\one\one\T/n$, and vary $T=S+h OJ_0 O^\mathsf T$, $J_0$ an orthogonal complex structure on the first five states' four-dimensional contrast space and zero elsewhere. Small fixed amplitude stays interior; both unmarked arms are constant. A rotation can change a coordinate square of $OJ_0O^\mathsf T$. If all power sums of the squares were constant, Newton's identities and continuity would fix each entry square. Therefore some power sum changes. Expanding the even row log cost in $h$ (all symmetric off-diagonal entries coincide), its coefficient at $h^{2k}$ is a positive multiple of the $k$th power sum. At some small $h$ the target moves with nonzero derivative along a rotation path. With $C=s_0I+(1-s_0)\one\one\T/n$ the observable perturbation is reduced by $s_0$, while active cells keep a positive floor. Over parameter distance $t$ the film TV and KL are $O(s_0t)$ and $O(s_0^2t^2)$; two-point testing and common halfway contamination yield the lower bound. Append zero columns for more symbols. At fewer states full unmarked views can avoid this loss. No analogous claim for $\sigma$ at one clock follows.

Figure~\ref{fig:channel} shows the loss of separation on a fixed five-state pair.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/channel.pdf}
\caption{\textbf{Weak midpoint reporting hides a fixed difference.} Two five-state chains at $q=3$ have different sampled production ($0.1432061$ and $0.1428972$) but identical unmarked laws. Each point uses the same chain pair under $C=s_0 I+(1-s_0)\one\one^\mathsf{T}/5$. Distances compare the two joint, folded, marked two-leg laws; both axes use logarithmic scales. No curve is fitted.}\label{fig:channel}
\end{figure}
\FloatBarrier

\subsection{A lower limit from a single, possibly garbled arm}
Within a middle report of mass $\rho$ and endpoint letter $i$, let $m$ be the average fractional multiplicity and $p$ the double-hit probability. Independent identical endpoint channels are permitted. Write $d=\sqrt{(m^2-p)_+}$, $\Phi(m,p)=4d\atanh(d/m)$ by continuity, infinite when $0=p<m$. Then
\[
              (q/2)\sum_{c,i}\rho_c\,\Phi(m_{ci},p_{ci})\le\tau_q\le\sigma,
\]
with equality on the left for identity marks and endpoints. For a true pair of hit probabilities $u,v$, the scalar Jeffreys cost is $sF(\sqrt{uv}/s)$, $s=(u+v)/2$, $F(y)=4x\atanh x$, $x=\sqrt{1-y^2}$, extended by zero at $y\ge1$. It is convex and decreasing: $F''=4(x/y^2-\atanh x)/x^3>0$, and the derivative jumps upward at one. Apply Jensen to its perspective and $\E\sqrt{uv}\le\sqrt{\E uv}$, then sum and use KL contraction. The scalar envelope is sharp without cross-cell constraints: at $p<m^2$ use the constant pair $m\pm d$, otherwise mix equal constant and equal Bernoulli-valued probabilities to match the two moments. A common physical generator need not attain all scalar envelopes. A sampled edge may reflect indirect paths; even equal physical rates at uniform $\pi$ can have unequal resolvent entries. Do not apply the displayed lower sum to a particular physical edge.

Thinning a rate-$q$ Poisson observation process to rate $p<q$ gives $T_p=\sum_{j\ge1}(p/q)(1-p/q)^{j-1}T_q^j$. Erase the geometric length and intermediate labels in path KL to get $\tau_p\le\tau_q$. For an irreversible chain a nontrivial directed cycle and a self-loop at its initial state can have different path ratios with the same endpoints; $T_q$ is strictly positive, so the contraction is strict. The $1/q$ expansion gives $\tau_q\uparrow\sigma$, allowing infinite one-way contributions. Absent edges in both directions contribute $O(q^{-1}\log q)$ or less.

Finite-sample bounds can use binomial intervals on both-hit and at-least-one-hit probabilities, with $m$ half their sum. At fixed total hits $h$ in $k$ records, the doubles $j$ have adjacent weight ratio $\gamma(h-2j)(h-2j-1)/[4(j+1)(k-h+j+1)]$, where $\gamma=4p_2p_0/p_1^2$ for the $0,1,2$ count probabilities. This is the tilted random-matching distribution \cite{wig,sch}; monotonicity permits lower-tail inversion without a multiplicity charge across nested tilts. Different coordinates still need protection. In the special blind-replacement model $C=(1-\lambda)I+\lambda\one\one\T/n$ one has $\lambda=1-(\tr G-1/n)/(\tr J-1/n)$, $\tr J>1/n$. For any endpoint event let $p_o$ be its reported-$k$ probability, $p_*$ its pooled probability, and $\rho$ the report mass. Its pure conditional probability is $p_o+\lambda(p_o-p_*)/(n\rho-\lambda)$, with $\pi_k=(\rho-\lambda/n)/(1-\lambda)$. Protect every denominator, spend uncertainty on $\lambda$ and the binomial events, and return the zero floor when inversion fails. At 35 million per arm and $\lambda=0.01$, 45/96 and 0/96 blind lower bounds were positive on examples A and B below, versus 96/96 and 52/96 when $\lambda$ was supplied. A well-estimated calibration need not yield a useful entropy bound.

\section{Missing names and an imposed timing arrow}\label{sec:time}
Here only the two-leg arm is used unless stated otherwise. A pure name $k$ appears with unknown state-only probability, otherwise the read is erased. A dark state never reports. Raw unconditioned endpoints supply $\pi$.

\begin{theorem}[Equal and unequal legs]\label{th:dark}
With equal-rate legs and full endpoint names, $4n-5$ distinct positive clocks and at most three dark names suffice to recover all physical unordered fluxes. At $n\ge5$ four dark names can defeat every clock even with an additional unmarked one-leg arm, changing both one edge's production and the total. At one known ordered schedule $0<p<q$, at most two dark names suffice to recover the directed generator, whereas three can conceal equilibrium versus positive production at that schedule.
\end{theorem}
\begin{proof}[Equal legs]
The unconditioned whitened split pair $Z(z)=\sym K_z^2$ expands as $I+2S/z+3\sym(L^2)/z^2+\cdots$, where in this proof $S=\sym L$, $A=\skw L$. Thus $(S^2-\sym L^2)_{ii}=\sum_j A_{ij}^2$. A pure tag $k$ gives the square $h_{ki}^2$ of $(T_{ki}-R_{ki})/2$ by mean hit squared minus double-hit probability. Its $z^{-2}$ coefficient times $\pi_k/\pi_i$ gives $A_{ki}^2$. Subtract known incident edges from the row degrees. For dark vertices $i,j,k$ the residuals satisfy $b_i=x_{ij}+x_{ik}$ etc., so $2x_{ij}=b_i+b_j-b_k$. This also handles zeros. Known remaining squared-edge graphs can similarly be completed on trees or odd unicyclic components by leaf stripping. Finally $\sqrt{\pi_i\pi_j}(S_{ij}\pm\sqrt{x_{ij}})$ gives the pair.

The rational functions $Z,h^2$ have denominator dividing $\chi^2$. Their limits at infinity ($I,0$) and zero ($ss^\mathsf T,0$) coincide between models with equal $\pi$. The cross numerator has degree $\le4(n-1)-1$ and a zero at zero; $4n-5$ positive zeros suffice. If the one-leg reference is also given, the same completion can be done at each clock before interpolation: the diagonal of $S_z^2-\sym(K_z^2)$ gives the degrees of the squared resolvent skew, with $S_z=\sym K_z$. Equation~\eqref{eq:interpolate} then needs only $2n-5$ nodes for $n\ge4$. With $n-1$ pure names conditional means and stationarity reconstruct the missing first matrix even without a separate arm. This does not shorten the one-arm $(n-3)$-name bound. On compact positive boxes with efficiency floors and fixed nodes the coefficients are Lipschitz between physical models: interpolate the cross numerator including the stationary endpoint, use bounded denominator coefficients to remove the first Laurent-coefficient error from the second. Min-discrepancy raw fits yield $O(\eps+N^{-1/2})$ entropy and $O(\sqrt{\eps+N^{-1/2}})$ sorted errors, $N$ per setting; the triangle perturbation gives matching orders for $n\ge3$.

For four dark labels extend $x=(1,2,4,-7,0)$ and $g=(1,1,1,1,-4)$ by zero, $B=xg^\mathsf T-gx^\mathsf T$. Take a skew-symmetric $A$ supported on the first four coordinates, with strict upper-triangular entries $(11,-9,-2,8,3,-1)$ in lexicographic order. Then $A\one=B\one=0$ and $AB=BA=0$. On $Q_\pm=\one\one^\mathsf T-nI+(3B\pm A)/150$ the plane of $A$ transposes, the complement agrees, and all reported tags miss that plane. Folding preserves the common symmetric part of any product of commuting resolvents, including any ordered pair of rates; unconditioned and erased laws agree by subtraction. Both chains are positive. Edge $02$ has rates $(22/25,28/25)$ or $(1,1)$. In the total difference the coefficient of $\log79$ is $8/(75n)$, verified by factoring the rational off-diagonal rates; rational independence of logs of primes proves inequality. Even a larger gap is possible: replace the skew by $B/40\pm[(1-1/40-e)/11]A$. At $e=0.01$ the five-state totals are $3.51874$ and $4.08800$. At $e=0$ one reverse rate vanishes in only one twin. This divergent gap is over a family of matched pairs, not one fixed law. No sign is ever obtained from the homogeneous experiment.
\end{proof}
Figure~\ref{fig:dark} compares three dark names with the four-dark counterexample.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/dark.pdf}
\caption{\textbf{Where the equal-leg reconstruction stops.} Left: after accounting for known incident squares, residual $b_i$ is the sum of the two unknown squares at vertex $i$; three such sums determine the triangle. Right: in the five-state construction, four names are dark and each state has mass $1/5$. The displayed pairs are physical rates $(Q_{02},Q_{20})$, not sampled fluxes. With these tags the film laws agree at every equal-leg rate.}\label{fig:dark}
\end{figure}
\FloatBarrier

\begin{proof}[Unequal legs]
At a pure $k$, $u=R_p(k,:)$, $v=T_q(k,:)$ give folded conditional matrix $M$, $m=M\one=(u+v)/2$ (view rows as columns), $mm^\mathsf T-M=hh^\mathsf T$, $h=(v-u)/2$. The unordered product factorization itself is elementary. To orient, let $H$ be the excursion duration from first departure at $k$ until return, $\lambda$ the exit rate. Conditioning discounted occupation on the initial hold and this excursion gives
\[
 T_{z,kk}=[1+\lambda\,\E\int_0^H e^{-zt}\dif t]^{-1}.
\]
It increases strictly with $z$ on a nontrivial irreducible chain. Since $R_{p,kk}=T_{p,kk}$, $h_k>0$, so divide the $k$th Gram column by its positive diagonal square root. If one row is dark, fill its forward row from $\pi^\mathsf TT_q=\pi^\mathsf T$. With all forward rows recovered, $Q=q(I-T_q^{-1})$ requires numerical $q$ but only the ordering $p<q$. The following two-dark inverse uses both numerical speeds. In whitened coordinates named rows of $K_q$, columns of $K_p$, and the stationary direction are known. The $n-2$ named coordinate axes and the stationary vector $s$ span a codimension-one space $U$ because $s$ has a nonzero component on each dark axis. Write
\[
 B=I-(q-p)K_q/q,\qquad B^{-1}=I+(q-p)K_p/p .
\]
The upper block row $[D,b]$ of $B$ and left block column $[Y;V]$ of its inverse relative to $U\oplus U^\perp$ are known. Thus the lower row is $[-z r^\mathsf T,z]$, $r^\mathsf T=VY^{-1}$. Its inverse has last diagonal $\gamma/z$ with $\gamma=(1+r^\mathsf TD^{-1}b)^{-1}$. The observed $\sym(B+B^{-1})=2I+(q-p)^2\sym(K_pK_q)/(pq)$ gives $z+\gamma/z$. For a real unit $x$, $0<x^\mathsf T K_q x\le1$ by accretivity and contraction; thus $B$ is strictly accretive and its final diagonal entry satisfies $0<z<1$. The inverse formula gives $x^\mathsf T B^{-1}x>1$ by accretivity of $K_p$, hence $\gamma/z>1$. Both compressions $D,Y$ are invertible, and the smaller root of the observed quadratic is $z$.

Conversely put a triangle skew $A$ on three dark labels in a uniform complete generator $Q_0=-nP$. On their contrast plane $A^2=-3I$. For $Q_1=Q_0+hA$, its pooled folded two-leg block is a scalar $c=\Re\{pq/[(p+n-i\sqrt3h)(q+n-i\sqrt3h)]\}$. Match by changing only that plane's symmetric drift from $-n$ to $-\lambda$ with $pq/[(p+\lambda)(q+\lambda)]=c$. For small $h$ the solution is nearby and the reversible rival stays positive. Tagged outside rows agree, as do erasures. This matches one preassigned pair, not all pairs with the same rival. The sign in the forward inverse came from an installed clock asymmetry, not from erasing the last remnant of an arrow.
\end{proof}

\subsection{Trading endpoint memory for programmed time}
If only one endpoint is kept, choose it by an independent fair coin. Use a past leg with any fixed independent timing law and backward kernel $H$, and three distinct known future rates $q_1,q_2,q_3$. A pure name supplies the row of $G_i=(H+T_{q_i})/2$; with one dark state, $\pi^\mathsf TG_i=\pi^\mathsf T$ fills the missing row. Set
\[
 E=(G_2-G_1)/(q_2-q_1),\quad F=(G_3-G_1)/(q_3-q_1),\quad
 M=E-F,\quad Y=q_2 E-q_3F .
\]
With $D_i=(q_iI-Q)^{-1}$, $E=-QD_1D_2/2$, $F=-QD_1D_3/2$, hence $MQ=Y$ and $M=-(q_3-q_2)QD_1D_2D_3/2$ is invertible on $\ker\pi^\mathsf T$. Therefore $Q=(M+\one\pi^\mathsf T)^{-1}Y$. This is a physically labeled divided-difference realization \cite{mayo}, not a fit of $H$. Two speeds $x,y$ can fail: scalar relaxations $\lambda$ and $xy/\lambda$ have the same contrast difference $y/(y+\lambda)-x/(x+\lambda)$; adjust the constant unknown past to match both. Two dark names can hide their reversible exchange at every speed: add a small multiple of $-(e_i-e_j)(e_i-e_j)^\mathsf T$ to the complete generator. All named rows and the stationary singleton remain unchanged. Neither reversible obstruction shows different entropy. At a known special past, a driven triangle and its reverse can also agree on two single-endpoint schedules when $xy=a^2+b^2$ for relaxation modes $-a\pm ib$ and past rate $x$.

One named edge costs less. With equal legs use a pure $j$ tag, endpoint colors $a$, $j$, other, and occupancy $\pi_j$. The conditional mean and squared half-difference of the hit of $a$ as functions of clock identify their high-frequency coefficients at $4n-7$ distinct positive speeds for $n\ge3$. Indeed, writing $\ell=n-1$, the mean has numerator degree at most $\ell-1$ over $\chi$. The half-difference vanishes at zero and after division by $z$ its numerator degree drops to $\ell-2$. Compare this last quantity squared between two models: the cross numerator has degree at most $4\ell-4$, so $4\ell-3$ matching values force equality. This is sufficient, not necessary. Cloning $j$ into two identical-exit states with incoming fractions $t,1-t$ and balanced internal flows keeps all macrostate forward and backward rows fixed. If the two copies are indistinguishable at endpoints and only one is tagged with efficiency proportional to $1/t$, its occupancy and physical flux are not identified. With a fair singleton endpoint and an external arrow, two banks of $2(n-1)+1$ speeds each suffice: vary future keeping past fixed in one, reverse the roles in the other. The conditional endpoint hit probability is a constant plus half the respective off-diagonal resolvent. Rational differences have numerator degree $\le2(n-1)$; at infinity twice the slope coefficient gives the respective physical rate or stationary reverse rate. Multiplication by $\pi_j$ gives directed fluxes.

On a fixed nontrivial positive box with all pure captures $\ge\eta$, and a compact speed band, the minimax directed-flux or signed-current loss at $n\ge3$ is of order
\[
        \min\{1,(\eps/\eta+(N\eta)^{-1/2})/(q-p)\}.
\]
Differentiating the excursion occupation formula gives a uniform positive derivative on the box and band (the first postdeparture hold lasts at least $t$ with probability $\ge e^{-(n-1)b t}$). Thus the correctly oriented row factors satisfy $h_k\ge c(q-p)$. For two feasible factors,
$\|hh^\mathsf T-ll^\mathsf T\|_F^2=(\|h-l\|^2\|h+l\|^2+[(h-l)^\mathsf T(h+l)]^2)/2$.
Conditional estimates cost $(N\eta)^{-1/2}$, contamination $\eps/\eta$, and inversion is stable on the box. A reversed triangle pair at strength $\pm\theta$ changes positive tagged conditional cells by $O((q-p)\theta)$ by joint analyticity and equal-clock symmetry. Common uniform capture $\eta$ gives raw KL $O(\eta(q-p)^2\theta^2)$ and TV $O(\eta(q-p)|\theta|)$; the unlabeled remainder agrees. The two-point lower follows. This is not an entropy lower from reversal. For the six-state anticommuting example in Section~\ref{sub:risk}, with lower skew block $\theta J_3$, $\theta$ and $-\theta$ have equal full-mark pilot laws but linear entropy separation; moving the second leg from $2$ to $2+d$ distinguishes them only to order $d\theta$. With all tags perfect the entropy penalty can likewise cost $1/d$ there.

For arbitrary dense unknown confusion $C$, measure schedules $(p,q),(q,p)$ and an independent equal mixture of unmarked single-leg references at $p,q$. Writing $G_\pm$ for the endpoint/report marginals, $\bar J=[\sym(\Pi T_p)+\sym(\Pi T_q)]/2>0$ gives $C=\bar J^{-1}(G_++G_-)/2$. Average only these marginals; unmix the joint plus-schedule film separately. At row singular-value margin $s_0$ the directed rate is $\min\{1,(\eps+N^{-1/2})/[s_0(q-p)]\}$, by the single forward-equation inverse and the oriented-factor bound. The uniform-replacement channel on the reversed triangles has positive dense cells on active symbols, raw differences $O(s_0(q-p)\theta)$ and corresponding quadratic KL at small margin; the resolved positive-cell triangle comparison covers margins bounded away from zero. This differs from rare but recognizable erasures.

For a finite pure-tag unequal-clock interval, bound both-self and neither-self probabilities $c,r$ conditional on the tag. The ordered roots of $t^2-(1+c-r)t+c=0$ are $u_k<v_k$. Where separated, the smaller root increases and the larger decreases with both probabilities. For $i\ne k$ let $H=\Pr(\{k,i\})$, $U$ the expected multiplicity of $i$ on no-$k$ records. Then $U+H=u_i+v_i$, $H=u_kv_i+v_ku_i$, giving $v_i=[v_k U-(1-v_k)H]/(v_k-u_k)$. Bound $U$ by separately bounding at-least-one and both events, then evaluate the linear-fractional expression at corners. Bonferroni binomial intervals apply conditional on each stratum size. If $T=T_0\pm\Delta$, set $A=T_0^{-1}$; when $\rho(|A|\Delta)<1$ the inverse radius is $(I-|A|\Delta)^{-1}|A|\Delta|A|$. Otherwise return the vacuous interval. The $p=3,q=16$, 35-million-attempt synthetic intervals on A and B below excluded balance in 96/96 each with respective median entropy intervals $[0.02367,0.16780]$, $[0.01169,0.10544]$. This method requires named rows; it does not implement the two-dark finite hypothesis of the population theorem. For per-off-name false report probability $\le\delta$, bound the report mass below by $m_k$ with separate confidence spending and enlarge conditional event bands by $\min(1,\delta/m_k)$. The pooled endpoint mass need not be enlarged. At conditional replacement $10^{-4}$ the protected intervals remained positive on those two configurations, at $10^{-3}$ all were vacuous. No calibration assay was performed. A separate stochastic assay must share the confidence budget. At a given post rate the KL per unit expected exposure for a specified reversal pair with all tags vanishes both as $p\downarrow0$ (bounded KL, divergent time) and as $p\uparrow q$ (KL quadratic in the gap); an interior optimum exists but does not optimize composite interval width.

\section{The direct-edge null and its nuisance currents}\label{sec:killed}
From now on both legs have the \emph{same} rate within each clip. Focus on a preselected physical edge $ab$. At a fast speed $z$ write $B=\Pi T_z=S+K$ in split symmetric and skew raw coordinates. The null $f=b$ does \emph{not} entail $K_{ab}=0$: excursions via other driven edges can bias an endpoint hit at a finite lag. Conversely an excess of observed nonself hits is not direct-edge production. We remove this ambiguity by eliminating all other coordinates, controlling the new terms with the data rather than assuming the hidden chain is reversible.

\begin{lemma}[Eliminating excursions]\label{lem:schur}
Put $C=\{a,b\}$ and let $H$ contain the other labels. In this section $C$ is an index set. Define
\[
 M=B_{CC}-B_{CH}B_{HH}^{-1}B_{HC},\quad
 U=\binom{I_2}{-S_{HH}^{-1}S_{HC}},\quad P=K_{H,:}U,\quad
 S_c=S_{CC}-S_{CH}S_{HH}^{-1}S_{HC}.
\]
Then $M=\Pi_C z(zI-Q_{CC})^{-1}$ and
\begin{align}
 M&=S_c+U^\mathsf T K U+P^\mathsf T B_{HH}^{-1} P, \label{eq:schur}\\
 J_e&=2z\pi_a\pi_b\,d/\det M,\qquad
 E_e=J_e\log[(m+d)/(m-d)]. \label{eq:killed}
\end{align}
Here $m=\sym(M)_{ab}$ and $d=|\skw(M)_{ab}|$, using the extended entropy convention at zero.
\end{lemma}
\begin{proof}
$S$ is positive definite by the accretivity argument for \eqref{eq:cal}. Thus the hidden principal blocks of $S,B$ are invertible. The principal $CC$ block of $B^{-1}=(I-Q/z)\Pi^{-1}$ is $M^{-1}$. This yields the discounted transfer of the chain killed upon exit, with positive determinant and $0\le M\le B_{CC}$ entrywise by path inclusion. The inverse of this two-by-two block gives \eqref{eq:killed}. Congruence with basis $[U,e_H]$ diagonalizes the symmetric cross block and leaves the Schur complement unchanged. The remaining cross blocks are $-P^\mathsf T,P$, giving \eqref{eq:schur}. Its odd correction obeys $\skw(B_{HH}^{-1})=-B_{HH}^{-\mathsf T}K_{HH}B_{HH}^{-1}$. The two exterior $P$ factors are linear in $K$: the correction contains three explicit skew factors, without a small-skew assumption. The even correction is positive semidefinite.
\end{proof}
Since $K\one=0=\one^\mathsf TK$, one can add a constant to either column of $U$ \emph{in the skew and $P$ terms}. Center hidden coordinates using the median of a measured central approximation and use that same fixed shift in its error bound. Do not change $S_c$. With $w_{ij}=U_{ia}U_{jb}-U_{ib}U_{ja}$ one obtains
\begin{equation}
 d\ \ge\ |w_{ab}|\,|K_{ab}|-\sum_{ij\ne ab,\,i<j}|w_{ij} K_{ij}|
       -|(P^\mathsf T\skw(B_{HH}^{-1})P)_{ab}|. \label{eq:lower}
\end{equation}

\subsection{An honest interval with full names}
For pure reported $k$ let $a_{ki},p_{ki}$ denote probabilities of at least one and of two hits of endpoint $i$. Then $v_{ki}=(a_{ki}+p_{ki})/2$, $S_{ki}=\pi_k v_{ki}$ and $K_{ki}^2=S_{ki}^2-\pi_k^2 p_{ki}$. In a six-state design enclose six stationary masses using a fresh fair endpoint from every clip including erasures, and $36+36$ fast conditional proportions. Each conditional event is binomial given its stratum size. Use the two-sided inversions, at $c=10$, of
\[
              k(\widehat v-v)^2\le2c v(1-v)+(2c/3)|\widehat v-v|.
\]
Total error is at most $156e^{-10}$ by Bernstein and a union bound, not by assuming independent nuisance estimates. Intersect transpose intervals; zeros of a sample size give $[0,1]$. Write $S=S_0\pm\Delta$. For an approximate inverse $A$ of $S_{0,HH}$ let $R_0=|I-AS_{0,HH}|+|A|\Delta_{HH}$. If its maximum row sum is below one, $(I-R_0)^{-1}|A|$ bounds $|S_{HH}^{-1}|$ entrywise by the Neumann series. Multiply this by the residual (including both data radii) of a central approximation to $-S_{HH}^{-1}S_{HC}$ to enclose $U$. Add $|A|K_{\max,HH}$ to $R_0$ and repeat to give $V\ge|B_{HH}^{-1}|$. Then $V^\mathsf T K_{\max,HH}V$ bounds $|\skw(B_{HH}^{-1})|$ with zero diagonal; enclose $P$ by $K_{\max,H,:}|U|_{\max}$. These substitutions give the nuisance terms in \eqref{eq:lower}. Failure of contraction is never evidence against the null. For intervals on $m$ and the diagonals use the even correction in \eqref{eq:schur}, intersect $m\le S_{ab}$ and $(S_c)_{ii}\le M_{ii}\le S_{ii}$. A lower determinant is the product of the lower diagonals minus the upper $m^2$, an upper the product of the upper diagonals. Plug into \eqref{eq:killed} only with positive protected denominators; an upper can be infinite.

The remaining challenge is a lower limit on the small observed $|K_{ab}|$. At tag $k=a,b$ count hits of the opposite label. The two latent hit probabilities are $v_k\pm\delta_k$, $|\delta_k|=|K_{ab}|/\pi_k$. Conditional on count $k'$ and total hits $h$, doubles $j$ have the distribution
\begin{align}
 \Pr_\gamma(j\mid k',h)&\ \propto\
 \frac{k'!\,2^{h-2j}\gamma^j}{j!(h-2j)!(k'-h+j)!},\label{eq:conditional}\\
 \gamma&=\frac{4p_0p_2}{p_1^2}
 =1-\frac{\delta_k^2}{[v_k(1-v_k)+\delta_k^2]^2},
 \qquad \max(0,h-k')\le j\le\lfloor h/2\rfloor.\nonumber
\end{align}
At $\gamma=0$ use the limiting point mass at $j=\max(0,h-k')$, including when the conditioning forces doubles. This is needed when a conservative substituted tilt is clipped to zero. The formula follows from multinomial multiplicities, with $p_2=v_k^2-\delta_k^2$, $p_0=(1-v_k)^2-\delta_k^2$. Its lower tail decreases in $\gamma$ by the monotone likelihood ratio. Given the two stratum sizes, independent preparations give a product of the stratum hit laws. Conditioning separately on each hit total preserves that product. For a proposed bound $|K_{ab}|\le x$ substitute the smaller tilts $g_k(x)=\max(0,1-[x/(S_{ab,L}(1-v_{k,U}))]^2)$, using the nuisance event. The lower convolution tail for the observed sum of doubles at these tilts dominates the discrete superuniform lower tail at the true tilts whenever $x\ge|K_{ab}|$. Thus rejecting $x$ at 0.042 costs at most $0.042+156e^{-10}<0.05$ jointly for all nested $x$. No conditioning \emph{on passing} the nuisance bounds or search over speeds is legitimate. Combine the resulting lower bound with \eqref{eq:lower} and \eqref{eq:killed}, using the measured coordinate upper for the other end.

At 35 million clips with $15/16$ fast at 16 and the rest at $48/107$, the first prescribed full-name records of the two examples below gave rationally bounded conditional tails $0.0175346,0.0389905$, physical current floors $0.063109,0.005437$, entropy floors $0.0289102,0.0002441$. The full reference-free interval in 96 fast-heavy replicates excluded zero 96 and 95 times respectively, with median entropy intervals $[0.03536,0.26253]$, $[0.01193,0.21841]$. On the globally reversible control it falsely excluded zero in 4/96 and on a driven balanced-edge control in 2/96. At 16 and 35 million attempts, two schedules and eight mechanisms, 2,593/3,072 entropy uppers were finite, 25 lowers missed truth and no uppers did. The strong cycle's uppers were all infinite. Among separate held-out balanced pairs 22/640 falsely excluded zero. Floating enclosures for this wider-camera series are distinct from the rational certificates for the first two records. The next experiment uses neither all endpoint names nor a generator template.

\section{A three-color test without a reference film}\label{sec:trials}
There are six physical names. Each endpoint resolves the two singletons specified in Table~\ref{tab:program} and one pooled other. In the same program two true middles are eligible to emit their own names, with arbitrary unknown state-only efficiencies, all other middles reporting erasure. Thus there are at most $3\binom{3+1}{2}=18$ raw categories. Program and clock are retained. They are set prospectively and do not change the generator. Naming is conditionally independent of the two legs given the true middle state. A zero capture probability is allowed, but missing required strata cannot produce a rejection. No previously pooled name is recovered. Fix $N=35{,}000{,}000$ attempts, $32{,}812{,}500$ at $z=16$, $2{,}187{,}500$ at $z=48/107$. Use the shares at both speeds (floor each allocation, put the remainder in the first). This costs $70$ million endpoint reads and expected integrated path time $19N/48$, not wall time. No reference generator, true efficiency or lower/upper rate box enters the following test.

\begin{table}[htbp]\centering
\caption{Six programs for one preselected physical edge $01$. All six endpoint names occur across the programs but only three colors occur in any clip.}\label{tab:program}
\begin{tabular}{rrr}\toprule Share (percent)&Eligible middle names&Endpoint singletons\\\midrule
64&0,1&0,1\\14&3,5&0,1\\11&2,4&0,1\\3&3,5&3,5\\3&2,4&2,4\\5&3,5&2,4\\\bottomrule\end{tabular}
\end{table}

\subsection{Why conditioning on nonself pairs works}
At a reported boundary name $i=0,1$, write $j=1-i$. With equal clocks the self probability is identical on both legs. Up to exchange the two latent laws on $i,j,o$ are $(s,v+\delta,w-\delta)$ and $(s,v-\delta,w+\delta)$ with $w=1-s-v$, $\delta=K_{ij}/\pi_i$. In the order $ii,ij,io,jj,jo,oo$ the probabilities are
\[
      s^2,\quad 2sv,\quad 2sw,\quad v^2-\delta^2,\quad
                       2(vw+\delta^2),\quad w^2-\delta^2 .
\]
Only the last three depend on skew at fixed symmetric margins, and their sum $(1-s)^2$ does not. They are observed directly when the singletons are $i,j$, even though the constituents of $o$ are not. Conditional on neither endpoint being self the two hit probabilities for $j$ become $v'\pm\delta'$ with $v'=v/(1-s)$, $\delta'=\delta/(1-s)$. Hence \eqref{eq:conditional} with these primed parameters applies to each retained count and hit total. Self events are still useful for nuisance estimation. At $\delta=0$ the information for $\delta^2$ at fixed $s,v$ is $(1/v+1/w)^2$, versus $1/[v^2(1-v)^2]$ if self was merged into other. The gain is about $1.16$--$1.35$ on the calibrated examples. It is information about a \emph{sampled squared skew}, not the achieved power on a physical edge.

\subsection{A simultaneous nuisance enclosure}
Use a fair independent endpoint drawn from each actual pair for stationary mass, using for each $\pi_i$ only the programs where its label is a singleton (both clocks, include erasures). Pool high-clock pure reports of each $i$ only over programs which resolve the needed features. For every visible orientation $ij$ measure $v_{ij}$ by the fractional mean of its endpoint hits. Conditional on report count $k$, their total is the sum of $2k$ independent Bernoullis before folding; the variance is $\le2k v_{ij}(1-v_{ij})$. The Bernstein inversions above with $2k$ and $c=10$ give bands. Include the two primed $v'$ in the nonself strata. The 24 visible orientations (including six diagonals) cover every unordered pair. Thus enclose all $S_{ij}=\pi_i v_{ij}$, intersect transposes and refine twice using $S\one=\pi$. Empty intersections give no rejection.

Also enclose coordinate and projected skews without estimating separate signs. For a fixed feature $H$ on the visible endpoint colors let $m$ be its mean averaged over legs, $\delta_H$ its half-difference, $\widehat m$ the average endpoint feature over its $k$ clips. Define $Y_t=-(H(X)-t)(H(Y)-t)$. Then
\[
 \E Y_m=\delta_H^2,\qquad \overline Y_m=\overline Y_{\widehat m}-(\widehat m-m)^2
 \le\overline Y_{\widehat m}.
\]
Independence of legs gives $\operatorname{Var}Y_m\le a^2$, $a=\operatorname{Var}_{\rm average}H$, by the arithmetic-geometric mean bound on the product of the two second moments about $m$. For any center $t$, $a\le\E_{\rm average}(H-t)^2$. With $H=0$ on other, use the marginal boxes on singletons to bound the latter above by
\[
        a_U=t^2+\sum_l \max_{v_l\text{ in band}}(H_l^2-2tH_l)v_l
           \quad (t=\widehat m).
\]
One-sided Bernstein at the fixed \emph{true} mean, followed by these deterministic substitutions, gives
\[
 \delta_H^2\le \overline Y_{\widehat m}+\sqrt{20/k}\,a_U+
                         20(\max H-\min H)^2/(3k)
\]
except on a tail of probability $e^{-10}$ or a marginal failure. Multiply its clipped square root by $\pi_{i,U}$ to bound the selected skew projection. Use 18 visible off-diagonal coordinate features and on each hidden row $h=2,\ldots,5$ the ten signed pairs $(1,\pm1),(1,\pm2),(2,\pm1),(1,\pm4),(4,\pm1)$ on $0,1$. Thus both $|K_{ij}|\le K_{\max,ij}$ and $|uK_{0h}+vK_{1h}|\le b_h(u,v)$ are enclosed. No adaptive choice of feature is used for concentration.

Apply the Schur enclosure of Section~\ref{sec:killed}. More explicitly let $A=S_{0,HH}^{-1}$, $R=|A|\Delta_{HH}$, $R_H=R+|A|K_{\max,HH}$. Require $\|R_H\|_\infty<1$, put $V=(I-R_H)^{-1}|A|$, and bound the radius of the bottom block of $U$ about $U_0=-AS_{0,HC}$ by $(I-R)^{-1}|A|(\Delta_{HC}+\Delta_{HH}|U_0|)$. Stack $I_2$ over $U_0$ and subtract the median hidden entry of each column from that entire column to obtain $\widehat U$. Stack a zero $2\times2$ block over the radius just obtained to form $\Delta_U$. Set $P_*=K_{\max,H,:}(|\widehat U|+\Delta_U)$. Then $C_3=(P_{*:0})^\mathsf T[V^\mathsf T K_{\max,HH}V]_{\mathrm{off}}P_{*:1}$ bounds the odd correction, where the diagonal of the bracket is set to zero. Enclose each $w_{ij}$ by $\widehat w_{ij}\pm r_{ij}$, charging rounding in its radius.

To separate the edge from nuisance circulation, choose the harmless global sign convention $k_{01}\ge0$ for $k=(K_{ij}:i<j)$; changing sign reverses neither magnitude nor constraints. Let $Dk=0$ be the five independent divergence equations. Collect the two-sided coordinate and feature bounds into $A_* k\le b_*$. Append two rows
\[
 \pm\sum_{i<j}\widehat w_{ij}k_{ij}-r_{01}k_{01}
       \le C_3+\sum_{ij\ne01}r_{ij}K_{\max,ij}+d .
\]
These follow from \eqref{eq:schur} even outside the physical null; only these last two right sides contain $d$. Writing $b_*$ for the right sides at $d=0$, $e$ the target unit vector, any $y\ge0$ and unrestricted $\lambda$ give
\begin{align}
 k_{01} &\le A_0+L_0d, \qquad L_0=y_{\rm last}+y_{\rm penultimate},\nonumber\\
 A_0&=b_*^\mathsf Ty+
       |e-A_*^\mathsf Ty-D^\mathsf T\lambda|^\mathsf T K_{\max}. \label{eq:dual}
\end{align}
This is just multiplication of the inequalities plus a coordinate bound on the residual. The optimizer need not certify feasibility or optimality: round proposed multipliers to rationals, clip inequality multipliers below at zero, and evaluate the residual exactly. Under the physical null put $x_*=\min(K_{\max,01},A_0)$ rounded upward. Failed enclosures, missing required strata or bad denominators fail closed; a weak dual can fall back to the direct observed upper.

\begin{theorem}[A finite-sample direct-edge test]\label{th:test}
Under the preceding six-program stationary independent-clip design, reject $f=b$ if the conditional lower tail of the total doubles in the two nonself boundary strata, evaluated at the observed total using \eqref{eq:conditional} with
\[
       g_i(x_*)=\max\{0,1-[x_*/(S_{01,L}(1-v'_{i,U}))]^2\},
\]
is less than $0.042$. The test has size at most $0.042+122e^{-10}<0.04755$ over every physical null, including driven networks with that one edge balanced.
\end{theorem}
\begin{proof}
There are $6+24+2=32$ two-sided marginal bounds, costing 64 individual tails and $18+4\cdot10=58$ one-sided product tails. With joint failure at most $122 e^{-10}$, all primitive bounds and every deterministic consequence through \eqref{eq:dual} are valid. On this event and under the null, $\kappa=|K_{01}|\le x_*$. For each retained boundary stratum,
\[
 \frac{|\delta'|}{v'(1-v')+\delta'^2}
       \le \frac{\kappa}{S_{01}(1-v')}.
\]
Hence the substituting tilts, rounded downward, are no larger than the true tilts. Conditional on the two nonself counts and their separate hit totals, the strata factor: conditioning first on the assignment of reports gives independent retained hit laws, and those laws depend on that assignment only through the counts. Thus the true-tilt convolution lower tail at the observed sum is superuniform. At $x_*$ the computed tail dominates it by monotone likelihood ratio and independent strata. A rejection with all nuisance bounds valid therefore implies that the true-parameter lower-tail probability is below $0.042$. Union bound, \emph{without conditioning on passing the nuisance event}, gives the size. The raw conditional number alone is not a globally valid $p$-value. Numerical implementations may upper-bound the tail: the ratios in \eqref{eq:conditional} decrease with $j$, allowing mode-centered integer numerator/denominator enclosures and geometric bounds for omitted tails. Rejecting only with an upper enclosure protects size.
\end{proof}

The same event supplies magnitude, not merely exclusion. Invert the nested tails on a $10^{-8}$ grid up to $K_{\max,01}$, taking $x_L$ the largest rejected bound (zero if none). At the true $\kappa$, rejection of any $x\ge\kappa$ implies the same bad true tail. Thus with the same coverage $x_L\le\kappa$. From \eqref{eq:dual}, \eqref{eq:killed}, and $\log((m+d)/(m-d))\ge2d/m$ obtain simultaneous lower endpoints
\begin{equation}
 d_L=(x_L-A_0)_+/L_0,\quad
 J_L=\frac{2z\pi_{0,L}\pi_{1,L}d_L}{S_{00,U}S_{11,U}},\quad
 E_L=\frac{2J_Ld_L}{S_{01,U}}. \label{eq:floor}
\end{equation}
Use zero for an unusable slope, inconsistent bounds or nonpositive denominator. Here $\det M\le M_{00}M_{11}\le S_{00}S_{11}$ and $m\le S_{01}$. The extractions in \eqref{eq:floor} were made after freezing the binary procedure, with no replacement of trials. They are lower bounds only; there is no orientation.

\subsection{All frozen experiments}
Index states $0,\ldots,5$. Construct a symmetric base flow on $i<j$ with entries $(7+((i+j+ij)\bmod7))/60$ for A and $(7+((2i+j)\bmod7))/70$ for B. Use stationary masses $(i+1)/21$ or $(9,16,9,16,9,16)/75$. Add signed circulations along cycles, positive on their orientation, negative in reverse. A uses $(012345)$ with strength $1/20$ and $(024)$ with $1/45$; B uses $(012),(135)$ each of strength $1/28$. Divide off-diagonal flows by their source mass and set diagonal to minus the exit rate. Thus $J_{01}=1/10$ or $1/14$. The simulated efficiencies are $(0.35,0.70,0.45,0.80,0.55,0.90)$; expected successful midpoint names are $5{,}976{,}666\,\frac23$ and $7{,}666{,}400$ respectively, not 35 million. The gate receives no efficiencies. Reverse a fixture by transposing the flows, balance its target by removing the first cycle only, or weaken the B target by removing nine tenths of that cycle. The reversible B control uses symmetrized flows. For new pair $l=0,1$ normalize the masses $(11,14,10,15,13,17)$ and $(15,9,12,8,13,10)$ respectively. Use base $(10+((3i+5j+2ij+l)\bmod11))/85$, add a nuisance $(1253)$ of strength $1/31$, and for the alternative only add $(0142)$ of strength $1/23$ or $(013)$ of strength $1/19$. These are specified networks, not random samples from natural kinetics.

The rule, six programs, seed 710208441 with separate case/replicate substreams, and retention of each first record were fixed before the binary experiment. From computed categorical laws draw the scheduled multinomials and use independent fair endpoint coins for stationary tallies. The integer/rational decision enclosures, including conditional recursions compared to 1,086 small factorial sums, apply to every one of the 832 decisions. The sampled frequencies are not exact power integrals. Table~\ref{tab:trials} includes the first-record lower limits, not best-case limits obtained by choosing a replicate.
\begin{table}[htbp]\centering\small
\caption{All preassigned synthetic conditions. A and B edge-balanced controls remain driven on other edges. Rejections concern only edge $01$. $J_L,E_L$ are the subsequent confidence floors from the first prescribed record of each condition.}\label{tab:trials}
\begin{tabular}{lrrrr}\toprule Condition & True $|J_{01}|$ & Reject / trials & First $J_L$ & First $E_L$\\\midrule
A&$1/10$&95/96&0.0483866&0.0143971\\
A, reversed&$1/10$&64/64&0.0504663&0.0157414\\
A, edge balanced&0&7/64&0&0\\
B&$1/14$&84/96&0.0187233&0.0023821\\
B, reversed&$1/14$&56/64&0.0383472&0.0099667\\
B, edge balanced&0&2/64&0.0057577&0.0002259\\
B, one-tenth target&$1/140$&1/64&0&0\\
B, reversible&0&0/64&0&0\\
New 0, balanced&0&0/64&0&0\\
New 0, target&$2/23$&46/64&0.0304413&0.0041337\\
New 1, balanced&0&2/64&0&0\\
New 1, target&$2/19$&64/64&0.0573771&0.0140531\\\bottomrule
\end{tabular}
\end{table}

There were eleven false exclusions in 320 null repetitions and no numerical fallbacks. In particular the first driven but balanced B record falsely excluded zero with conditional tail upper $0.02643255$. This is a coverage error, not a newly discovered current. The unusually high $7/64$ on balanced A is shown without pooling it away. At the first A and B records the physical-null ceilings $x_*$ were $0.000181884$ and $0.000406198$, and conditional-tail uppers $0.00000788$ and $0.00382702$. The nonself stratum counts were $(90632,149143)$ and $(59890,87703)$, with 3300 and 4034 doubles. At the weak target 63 of 64 did not exclude balance. For A, B and the two new alternatives simultaneous 95 percent binomial lower confidence endpoints for the \emph{simulated} rejection probabilities are $0.9353,0.7793,0.5747,0.9338$ (four one-sided tails of $0.0125$). These are neither guaranteed point-alternative powers nor a uniform separation over all unbalanced edges.

Figure~\ref{fig:decisions} separates the repeated decisions from the magnitude statement on each first record.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/decisions.pdf}
\caption{\textbf{What the reference-free test detected.} Five balanced controls appear first, then the weak target, then the other alternatives. Left: observed rejections across all 832 repetitions, each based on 35 million clips; the fractions are empirical, not power bounds. Right: for the first prespecified record only, diamonds show the lower limit $J_L$ and vertical ticks the true $|f-b|$; coincident symbols indicate equality. The second row is a false exclusion. Exact values, including entropy floors, are in Table~\ref{tab:trials}.}\label{fig:decisions}
\end{figure}
\FloatBarrier

\section{What retuning buys, and what it cannot emulate}\label{sec:prices}
Comparing an achievable power bound for a \emph{different test} with an upper bound on every test using the permanently fixed target names quantifies the value of switching names on the specified alternatives. The permanently fixed comparator always uses endpoint colors $0$, $1$, other and the true middle $0$, or $0$ and $1$, or erasure. It sees every folded cell allowed by that specification. It is not the most informative static three-color instrument over all possible codes.

For a physical rival with edge $01$ balanced, let $P_z,V_z$ be the complete narrow raw laws of truth and rival. The rational upper $k(z)=\sum_u(P_{zu}-V_{zu})^2/[2\min(P_{zu},V_{zu})]$ bounds either directional KL by Taylor's formula for $x\log x$. Over an independent schedule use $K=\sum N_z k(z)$. A size-0.05 test of power $\beta\ge0.05$ obeys $\operatorname{kl}(\beta\|0.05)\le K$. A sometimes sharper bound uses $C=\sum N_z\sum(P_{zu}-V_{zu})^2/V_{zu}<1$: product chi-square is $\le e^C-1\le C/(1-C)$, hence $\beta\le0.05+\sqrt{0.05\cdot0.95 C/(1-C)}$ by covariance under the rival. Construct rivals in stationary flow coordinates, checking nonnegativity, conservation and equality of the target fluxes exactly. Hidden stationary masses may differ; the two visible masses and pure capture probabilities agree. For an adaptive bounded-speed comparison one \emph{single} rival must work throughout the band. On each of 32 equal subdivisions of $[2/5,16]$ put both films over the product of squared monic characteristic denominators. In the degree-20 Bernstein basis each column is two positive probability vectors times a common positive denominator coefficient. At every interior rate both laws are therefore mixtures of these control pairs with the same convex weights. Joint convexity and the adaptive conditional KL chain rule now bound any common history-dependent randomized speed policy of at most $N$ attempts. No reset time credit or hidden label is given to this comparator.

Table~\ref{tab:fixed} gives outward-rounded upper bounds on B. Regular means half each at $3,16$. The 17-speed grid is $768/(48+13j)$, $j=0,\ldots,16$, counts as equal as possible with the remainder at the middle node. It already identifies the target in population; like the fast-heavy design it costs $19N/48$ expected path time.
\begin{center}\begin{minipage}{\linewidth}\centering\captionsetup{hypcap=false}\captionof{table}{Upper bounds for fixed target-name receivers on alternative B. The final column permits adaptive speeds in the entire band.}\label{tab:fixed}\small
\begin{tabular}{lrrrr}\toprule Fixed receiver & Regular & Fast-heavy & 17 speeds & Any adaptive band\\\midrule
Tag 0: maximum power, B &0.325&0.093&0.210&0.481\\
Tags 0,1: maximum power, B &0.585&0.106&0.328&0.775\\
Tags 0,1: joint KL upper, B &1.094491&0.030876&0.384191&1.796649\\\bottomrule
\end{tabular}
\end{minipage}\end{center}
These are upper bounds from particular physically valid rivals, not results of presuming the rival optimizer found a least favorable point. A concrete band witness and the finite check are specified in Appendix~\ref{app:rival}.

\paragraph{A test with fixed, alternative-specific templates.}
To lower-bound achievable power, design one branch for A and another for B using their known \emph{alternative} films. Once fixed these tests do not query either generator when applied. Under a null all rates, masses and efficiencies are free subject to the measurement model. In each visible direction with forecast $e$ successful reports use quota $\lfloor e-\sqrt{40e}\rfloor$ fast reports, failing closed on a shortage. Take first occurrences or equivalent uniform subsets of aggregated counts. Conditional on the numbers of reports their endpoint rows have the required independent laws; different gates need not be independent. Stationary windows use a fair visible endpoint. A fixed marginal window at nominal mean $v$ with sample size $n$ has halfwidth $\sqrt{20v(1-v)/n}+20/(3n)$ with outward rational rounding. Add coordinate and hidden-row projected upper gates using fixed centered products as in Section~\ref{sec:trials}. Passing outside the corresponding fixed parameter envelopes costs at most $e^{-13/4}<0.039$ by inversion of the one-sided Bernstein inequality: one failed parameter condition suffices. No union over necessary gates under this remote null is required.

Inside the envelopes, \eqref{eq:lower} with gradient freedom $Dk=0$ bounds the physical-null target skew by a fixed $x_*$. A fixed weighted feature $H=\one_j+c\one_i$, $c$ the rounded nominal $v/(1-s)$, improves the boundary score by using the zero self skew. The score on a quota is $\sum-(H(X)-t)(H(Y)-t)$ using nominal centers $t$. Mean per record is $\delta_H^2-(m_H-t)^2$. For a balanced rival inside an envelope this is at most $(x_*/\pi_{i,L})^2$. The second moment is the product of directional second moments about $t$, i.e. $a^2-(1-2t)^2\delta^2$ for $a=t^2+(1-2t)v+(c^2-2tc)s$. Bound $a$ on its box, then the variance by subtracting a bound on the squared mean. For the sum of independent bounded scores of total variance $V$, the Berry--Esseen remainder is at most $0.56/\sqrt V$ since each score range is at most one: for a centered summand $Z$, $\mathbb E|Z|^3\le\mathbb EZ^2$. The general independent-summand constant in \cite{be} is below $0.56$; an identically-distributed bound is not being used. A threshold $\mu_{0,U}+z_0\sqrt{V_{0,U}}$ rounded up gives composite local size $\le 1-\Phi(z_0)+0.56/\sqrt{V_{0,L}}$. At a true template evaluate its mean and variance directly, then subtract the gate/shortage error and Berry--Esseen remainder from its one-sided normal power. This never conditions a normal approximation on having passed the gates.

In the switched narrow/narrow program the quotas at tags $(0,1)$ are $(346258,1392516)$ on A and $(876060,3124799)$ on B. The certified $x_*$'s are $0.000285661,0.000591099$, the cuts $118.63109,141.44694$, standardized null margins $1.765,1.759$ and alternative margins at least $3.0783,0.8950$. The summed gate failure bounds are $0.0036365,0.0036819$; the local sizes at most $0.0499044,0.0499623$. For the union, splitting at $\pi_0=2/25$ always puts one branch's stationary window in a remote tail of probability below $e^{-20}$. Thus size of the union is below $0.05$, not twice $0.05$. Separate wider instruments repeat the same construction with additional observed coordinates. Table~\ref{tab:templates} summarizes the certified power lower bounds.
\begin{center}\begin{minipage}{\linewidth}\centering\captionsetup{hypcap=false}\captionof{table}{Certified lower power bounds for alternative-specific fixed rules, by receiver.}\label{tab:templates}\small
\begin{tabular}{lrr}\toprule Receiver, fixed rule & A & B\\\midrule
Both axes narrow and retuned & 0.98385 & 0.80032\\
Wide endpoints, retuned narrow middle & 0.98230 & 0.90582\\
Wide middle, retuned narrow endpoints & 0.98391 & 0.96787\\
Both axes wide & 0.98450 & 0.97966\\
Both axes wide, alternative full-name rule & 0.98768 & 0.93638\\\bottomrule
\end{tabular}
\end{minipage}\end{center}
The last row is a separate full-name construction: use 78 stationary/any/both windows with $c=11$, quotas $\lfloor 0.99 N_{\rm fast}\pi_i\eta_i\rfloor$, Bernstein envelope $c_0=13/4$, the full-name Schur bound and raw opposite-name score centered at $(0.0707,0.0353)$ or $(0.0472,0.0265)$. The local conditional-skew caps are $0.00012343,0.00035762$, cuts $136.885,171.103$, local sizes $\le 0.044886,0.043817$ and gate failure $<0.002645$. The same stationary split and normal remainder give the last row. These are certified lower bounds for these particular tests, not exact powers or rankings of optimal tests. At B the switched test beats the fixed two-tag ceiling by at least 0.69432 at the matching schedule and 0.02532 even permitting that receiver adaptive speeds in the band. No analogous uniform power claim at every positive current is possible. In fact both old narrow/narrow template windows require a stationary reading of label 0 no greater than 0.120260602. With $31{,}150{,}000$ such reads, Hoeffding puts their union power below $10^{-6171}$ and $10^{-222973}$ on the two new alternatives. This refutes transfer of that test, not usefulness of the hardware. Those template guarantees are not the power of Theorem~\ref{th:test}.

\paragraph{Dataset simulation and one-record heralding are different costs.}
If a simulator sends the entire fixed-receiver data to a synthetic switched experiment within worst total variation $\epsilon$ on B and a physical rival, append the switched decision rule. Data processing forces
\[
 \operatorname{kl}(0.80032-\epsilon\ \|\ 0.05+\epsilon)\le K
\]
where the left power exceeds the right size. Substituting the fast-heavy, 17-speed and adaptive-band two-tag KL bounds of Table~\ref{tab:fixed} gives strict lower errors $0.3142,0.1707,0.0058$ respectively (matching, 17 speeds, adaptive). For simulating the full-name fast-heavy experiment the full-name lower power $0.93638$ gives strict errors $0.3812,0.2315,0.0427$ for the same two-tag comparisons; for one tag they are $0.3957,0.2975,0.1533$. These are directional simulation deficiencies, not error bars on $J_e$ or $E_e$. On the identical schedule full-to-fixed simulation costs zero by merely merging labels.

In a separate, distribution-free \emph{single-record} experiment ask to transmit a truthful unordered endpoint pair at a common herald probability $\rho$ for every raw input, with the genuine middle name transmitted with conditional probability $d_{\rm tag}$ (else erased). Choose uniformly $e$ endpoint singletons and $t$ eligible middle names independently per clip; $2\le e\le n-2$. Herald visible unequal pairs and thin visible ties by $(e-1)/(n-1)$. Then
\[
                 \rho=\frac{e(e-1)}{n(n-1)},\qquad d_{\rm tag}=\frac{t}{n}.
\]
These resource ceilings also hold for correlated choices of programs with no separate flag distinguishing an unselected name from true erasure. On an erased middle, any distinct pair involving an omitted endpoint has a nonsingleton fiber, hence cannot truthfully be heralded. Average over distinct inputs to bound $\rho$. For a fixed pair let $a$ be its herald probability at each program on a truly erased middle. A named middle omitted there has exactly that erased read and cannot be transmitted as a genuine name. Thus $n\rho(1-d_{\rm tag})\ge\sum_k\E[\one_{\{k\text{ omitted}\}}a]=(n-t)\rho$. At six with two singletons and two eligible middles the fidelities cost a $1/15$ endpoint herald rate and a further $1/3$ conditional middle transmission, in addition to physical dropout. This statement concerns exact raw-channel emulation, not the statistical deficiency of fitted Markov models and not the best static codebook for testing.

\section{Scope}
Equal-clock reversal invariance is exact. In particular, a small conditional tail does not identify a sign, a sampled-chain edge contribution need not lower-bound the corresponding direct edge, and a private design valid for every fixed chain almost surely does not certify every chain after a clock is revealed. The acquisition budgets count independent stationary preparations and expected path duration, not dead time, interventions, or thermalization. Specificity errors, unobserved state aggregation, asymmetric detectors, time-dependent rates and hidden parallel physical channels can all invalidate a thermodynamic interpretation. Poor direct inversions are possible even at very large counts. For example, a matched-label, matched-budget ablation on A and B gave adaptive median absolute entropy errors 0.03097 and 0.01229, versus 0.02639 and 0.00419 with second speed fixed at 16; this is not proof that a fixed speed wins uniformly. In a separate unequal-clock interval series the hard-fixture positive counts at eight million attempts were 63/96 and 6/96 although both were 96/96 at sixteen million. Effect size, receiver cost, and a worst-case population theorem are three different quantities. No real trajectories or hidden physical heats were measured.
\appendix
\section{A finite rival certificate}\label{app:rival}
For auditing the adaptive two-tag B ceiling, the following rational masses and off-diagonal stationary flows specify one common null rival on the whole speed band, independent of the policy. Entries in each row are in increasing destination order excluding the diagonal. Diagonal rates are set by row sums. Dividing each flow by its source mass yields rates. All masses are positive and sum to one, all rates lie in $[0.015,7]$, incoming and outgoing flows agree at each vertex and the first two opposite flows agree.
With flows as in Table~\ref{tab:flows}, the masses in label order are
\[
\begin{aligned}
 (\pi_0,\pi_1,\pi_2)&=\left(\frac{3}{25},\frac{16}{75},\frac{3387213299}{50000000000}\right),\\[2pt]
 (\pi_3,\pi_4,\pi_5)&=\left(\frac{138981354367}{10^{12}},\frac{12920829471}{62500000000},\frac{759623324351}{3\cdot 10^{12}}\right).
\end{aligned}
\]
\begin{center}\begin{minipage}{\linewidth}\centering\captionsetup{hypcap=false}\captionof{table}{Off-diagonal stationary flows for the two-tag band rival, in units of $10^{-12}$.}\label{tab:flows}\scriptsize\begin{tabular}{r@{\quad}rrrrr}\toprule Source & \multicolumn{5}{c}{Off-diagonal flow numerators}\\\midrule
0 & 106806394983 & 3779602641 & 1800010000 & 592672658498 & 1800009999\\
1 & 106806394983 & 425277369535 & 90344988290 & 3200010000 & 99260847317\\
2 & 363740248924 & 1016173990 & 474209851863 & 474209851863 & 474209851863\\
3 & 2084730315 & 487829393068 & 2084730316 & 2084730315 & 572269331674\\
4 & 3101009073 & 3101009073 & 1352446149389 & 496199938913 & 3101009073\\
5 & 231126292826 & 126136639011 & 3798126622 & 3798126622 & 785781864845\\
\bottomrule\end{tabular}\end{minipage}\end{center}
To reproduce the band check, project each conditional endpoint row onto $(0,1,o)$ and sum its folded product with weights $\pi_i\eta_i$ in the active name and $\pi_i(1-\eta_i)$ in the erased stratum (use zero $\eta_i$ outside $\{0,1\}$). Write $A=\chi_B^2$ for the squared characteristic factor of B and $G$ for that of its rival. For each cell interpolate the numerators $AP$ and $GV$ of degree $\le10$ at integers 1 through 11. Put $AG,(AP)G,(GV)A$ over the degree-20 Bernstein basis on $[2/5,16]$ and bisect five times by de Casteljau. If the column coefficients are $d,x_u,y_u$, verify $\sum x_u=\sum y_u=d$ and positive entries. On each column compute $N\sum_u(x_u-y_u)^2/[2d\min(x_u,y_u)]$ and round the maximum up to six decimals. The result is $1.796649$. Conditioning on histories does not change the rival or this upper. Compare binary KL with the $\atanh$ log series and geometric remainder. This finite calculation is distinct from an optimization over adversarial generators.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at the EQP.ai research laboratory, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.2 assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. Gemini Neon High reviewed the penultimate manuscript. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}